\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl,etoolbox,float,fancyvrb}
\usepackage[bookmarksnumbered=true,pdfstartview=FitH,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}
\renewcommand{\themaintheorem}{\Alph{maintheorem}}
\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\theoremstyle{definition}
\newtheorem{research}{Question}
\AtBeginEnvironment{research}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{theorem}{\Needspace{5\baselineskip}}
\AtBeginEnvironment{maintheorem}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\newcommand{\piece}[3]{%
  \par\Needspace{14\baselineskip}
  \setcounter{section}{0}\setcounter{subsection}{0}\setcounter{maintheorem}{0}%
  \setcounter{figure}{0}\setcounter{table}{0}%
  \renewcommand{\thesection}{#1.\arabic{section}}%
  \renewcommand{\theHsection}{#1.\arabic{section}}%
  \renewcommand{\theHequation}{\theHsection.\arabic{equation}}%
  \renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}%
  \renewcommand{\themaintheorem}{#1.\Alph{maintheorem}}%
  \renewcommand{\theHmaintheorem}{#1.\arabic{maintheorem}}%
  \renewcommand{\thefigure}{#1.\arabic{figure}}%
  \renewcommand{\theHfigure}{#1.\arabic{figure}}%
  \renewcommand{\thetable}{#1.\arabic{table}}%
  \renewcommand{\theHtable}{#1.\arabic{table}}%
  \phantomsection\label{part:#3}\pdfbookmark[0]{#1. #2}{unit#3}%
  \begin{center}\large\bfseries #1. #2\end{center}\par\nobreak}
\providecommand{\theHmaintheorem}{}
\providecommand{\theHtheorem}{}
\providecommand{\theHtable}{}
\providecommand{\theHfigure}{}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Lubinsky's alternation problem and the orders of improvement in entire approximation}}
\title[Alternation and bandwidth]{Lubinsky's alternation problem and the orders of improvement in entire approximation}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
For every positive $\alpha$ other than an even integer, Lubinsky's alternation conditions for $|x|^\alpha$ at exponential type one hold at every error from the minimum to infinity. Each level has a unique real solution. The contact offsets distinguish the minimizer. The contact displacement has a uniform arctangent profile on the scale $2\alpha B/(E-B)$, where $B$ is the minimum and $E$ the error. We determine the unique norming measure at the minimum.

For targets differing from an entire function of smaller type by a rapidly decreasing continuous function, the first improvement at positive error as type increases has odd order. Every positive odd order occurs.
\end{abstract}
\maketitle
There are two ways to move away from a best approximation. One can hold the type fixed and vary the common error at the extrema, or increase the type and minimize again. Contact positions control the first change. The norming measures determine the order of the second.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}Xr@{}}
\toprule
I. & \hyperref[part:unitI]{The error level and the location of the contacts} & \pageref{part:unitI}\\
II. & \hyperref[part:unitII]{Variation of the bandwidth and all odd orders} & \pageref{part:unitII}\\
\bottomrule
\end{tabularx}
\end{minipage}\par\medskip

\begingroup
\piece{I}{The error level and the location of the contacts}{unitI}
\definecolor{ink}{RGB}{26,69,101}
\definecolor{sea}{RGB}{24,101,91}
\definecolor{rust}{RGB}{155,58,35}
\newcommand{\dd}{\,d}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\pf}[1]{\hyperref[I:proof:#1]{p.\,\pageref*{I:proof:#1}}}
\newcommand{\markpf}[1]{\phantomsection\label{I:proof:#1}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,ink!85,semithick}}

\newcommand{\B}{\mathcal B}
\newcommand{\Z}{\mathcal Z}
\newcommand{\D}{\mathcal D}

\section{The alternation conditions}
Let $\B$ denote the entire functions of exponential type at most one. For a continuous real function $F$ on the line write
\[
 B(F)=\inf_{H\in\B}\|F-H\|_\infty .
\]
Take $F(x)=|x|^\alpha$, where $\alpha>0$ is not an even integer, and put $k=\lceil\alpha/2\rceil$. Lubinsky \cite[Theorem 1.2(b)]{lub} proved that the best approximant is unique and that its residual $R=F-H$ satisfies
\begin{equation}\label{I:test}
\begin{gathered}
 0=y_0<y_1<\cdots,\qquad (j-1)\pi\le y_j\le j\pi\quad(j\ge1),\\
 R(\pm y_j)=(-1)^{j+k}E\quad(j\ge0),\qquad E=\|R\|_\infty<\infty .
\end{gathered}
\end{equation}
In Remark~(b) following that theorem he proposed that these conditions characterize the best approximant. The location of a contact \emph{within} its interval decides the question.

\begin{maintheorem}\label{I:answer}
For each $E\ge B(F)$ there is precisely one real entire $H\in\B$ satisfying \eqref{I:test} at level $E$. It is even. All its contacts are listed in \eqref{I:test}. Moreover,
\[
\begin{array}{rll}
 E=B(F)&\Longrightarrow& y_j=(j-1)\pi+o(1),\\
 E>B(F)&\Longrightarrow& y_j=j\pi+o(1).
\end{array}
\]
In either row the absolute deviations divided by $j$ are summable. The criterion also distinguishes the minimum among complex solutions.
\end{maintheorem}

More precisely, writing $B=B(F)$, Theorem~\ref{I:trans} gives
\[
 \sup_{j\ge1}\left|y_j(E)-y_j(B)-
          2\arctan\frac{j\pi(E-B)}{2\alpha B}\right|\longrightarrow0
                        \qquad(E\downarrow B).
\]
The best approximation to $|x|$ and the one with twice its error both alternate in the prescribed intervals. Their normalized errors tend to opposite cosines at infinity. The distinction comes from a single polynomial coefficient before passage to the line.

\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule \textbf{Result}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
Theorems~\ref{I:answer}, \ref{I:class}&Alternation and the criterion for best approximation&\pf{answer}\\
Theorem~\ref{I:trans}&Uniform transition and the constant from the measure&\pf{trans}\\
Theorem~\ref{I:law}&The derivative in terms of the contact points&\pf{law}\\
Theorem~\ref{I:dual}&The norming measure and interpolation at type one&\pf{dual}\\
Corollary~\ref{I:complex}&All complex solutions at a prescribed level&\pf{complex}\\
\bottomrule
\end{tabularx}
\end{center}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.35cm,y=1.02cm]
\foreach \x in {0,1,...,4}{
 \draw[ink!24] (\x,.37)--(\x,-2.57);
 \node[ink,font=\small] at (\x,.65) {\ifnum\x=0 $0$\else\ifnum\x=1 $\pi$\else $\mathrm{\x}\pi$\fi\fi};
}
\foreach \y in {0,-1.55}{\draw[ink!42] (0,\y)--(4.28,\y);}
\node[anchor=east,sea] at (-.12,0) {$E=B$};
\node[anchor=east,rust] at (-.12,-1.55) {$E>B$};
\foreach \a/\b/\c in {0/.47/.84,1/.30/.90,2/.21/.93,3/.15/.945}{
 \draw[sea,thick,->] (\a+\b,-.33)--(\a,-.33);
 \fill[sea] (\a+\b,0) circle (2.25pt);
 \draw[rust,thick,->] (\a+\c,-1.88)--(\a+1,-1.88);
 \draw[rust,line width=1pt,fill=white] (\a+\c,-1.55) circle (2.25pt);
}
\fill[sea] (0,0) circle (2.25pt);
\draw[rust,line width=1pt,fill=white] (0,-1.55) circle (2.25pt);
\draw[ink,decorate,decoration={brace,amplitude=4pt,mirror}] (2,-2.26)--(3,-2.26)
 node[midway,below=5pt] {$y_3\in[2\pi,3\pi]$};
\node[sea,fill=white,inner sep=1pt] at (2,-.84) {$y_j(B)=(j-1)\pi+o(1)$};
\begin{scope}[shift={(9.60cm,-2.06cm)},x=.85cm,y=2.57cm]
\draw[ax](-3.1,0)--(3.42,0);
\draw[ax](-3.1,0)--(-3.1,1.16);
\draw[ink!45,dashed](-3.1,1)node[left,ink]{$\pi$}--(3.04,1);
\draw[ink!40,dashed](-3.1,.5)node[left,ink]{$\frac\pi2$}--(0,.5)--(0,0);
\draw[ink,line width=.95pt,samples=95,domain=-3.05:3.05] plot(\x,{atan(exp(\x))/90});
\fill[sea](0,.5)circle(2.2pt);
\foreach \a/\b in {-2.30259/{1/10},0/1,2.30259/10}{\draw[ink] (\a,0)--++(0,-.034)node[below]{$\b$};}
\node[ink] at (0,1.18){$2\arctan t$};
\node[below,ink] at (0,-.25){$t=j\pi(E-B)/C_F$};
\end{scope}
\end{tikzpicture}
\caption{The contacts at two error levels are shown schematically on the left. The curve on the right gives their limiting displacement as a function of the rescaled index on a logarithmic axis. At $t=1$ the displacement is half an interval.}\label{I:picture}
\end{figure}

\section{A class of targets and the polynomial construction}
Write $F(x)=f(x^2)$. We use the orientation in which $R(0)=E$.
\begin{maintheorem}\label{I:class}
Let $f$ be continuous on $[0,\infty)$ and smooth on $(0,\infty)$. Suppose that for some integer $m\ge0$, $(-1)^{m+1}f^{(m+1)}$ is completely monotone and nonconstant. Then $0<B(F)<\infty$, and Theorem~\ref{I:answer} holds with the sign $(-1)^j$ in \eqref{I:test}. In this orientation
\[
 R(x)=
 \begin{cases}
 -E\cos x+o(1)& E=B(F),\\
 \phantom{-}E\cos x+o(1)& E>B(F)
 \end{cases}
 \qquad (x\to+\infty).
\]
\end{maintheorem}

Complete monotonicity of $g$ means $(-1)^l g^{(l)}\ge0$ for all $l\ge0$. The examples include nonconstant finite positive mixtures of Gaussians, $(a+x^2)^{-b}$ for $a,b>0$, and $(-1)^{l+1}x^{2l}\log|x|$ for positive integers $l$. Applying the theorem to $f(t)=(-1)^k t^{\alpha/2}$ proves the power assertion.

\smallskip\noindent\emph{Removal of the polynomial growth.}
By the Bernstein--Widder theorem, after subtracting a polynomial to remove a possible atom at zero, we have
\begin{equation}\label{I:lap}
 (-1)^{m+1}f^{(m+1)}(t)=\int_0^\infty s^m e^{-st}\dd\nu(s),\qquad
 \int_0^1 s^m\dd\nu(s)+\int_1^\infty s^{-1}\dd\nu(s)<\infty ,
\end{equation}
where $\nu$ is a nonzero positive measure on $(0,\infty)$. The second integral is finite by Taylor's formula backwards from $1$ to $0$, integrating $t^m|f^{(m+1)}(t)|$ and using positivity. Polynomial summands can be restored to all approximants. For $l>m$ we have $f^{(l)}(t)=O_l(t^{m+1-l})$ for $t\ge1$, by \eqref{I:lap}. Lower derivatives grow at most polynomially. In particular $F^{(l)}(x)=O_l(|x|^{2m+2-l})$ for $l>2m+2$ at infinity.

Choose a real even Schwartz function $\psi$ with smooth Fourier transform equal to one near zero and supported in $[-a,a]$, $a<1$, in angular frequency. Then $Q=F*\psi$ satisfies
\[
 |Q(z)|\le C(1+|z|)^N e^{a|\Ima z|},\qquad
 (F-Q)^{(l)}(x)=O_{l,M}(|x|^{-M})\quad (|x|\to\infty)
\]
for every $l,M$. For the first estimate integrate by parts in the Fourier integral for $\psi$. For the second, cut $F$ off smoothly near zero, expand to high order on $|t|<|x|/2$ in the convolution, and use the vanishing positive moments of $\psi$. The discarded compact part contributes a rapidly decreasing convolution.

Put $q=1-x^2/(2n^2)$. The best error on $[-2n,2n]$ by polynomials in $q$ of degree below $n$ tends to $B(F)$. Indeed for any real even competitor $H$ of finite error, $H-Q$ is bounded on the line. Replace this difference by $(H-Q)(b\,\cdot)$ with $b<1$ close to one. The increase in error is at most $\|u-u(b\,\cdot)\|_\infty=o(1)$ for $u=F-Q$. Symmetrization permits real even competitors. The modified approximant has the growth bound of $Q$ with $a$ replaced by $\max(a,b)$ by Bernstein's inequality. On the ellipse of parameter $e^v$ with foci $\pm2n$, Chebyshev truncation at $2n-2$ therefore costs $O_v((1+n)^N e^{2n(\max(a,b)\sinh v-v)})=o(1)$ for small fixed $v>0$.

Conversely, subtract these truncations of $Q$ from any sequence of even polynomials of degree at most $2n$ with bounded errors. The differences are bounded on the intervals. The Bernstein--Walsh bound on compact sets has factor $\exp(2n|\Ima\arccos(z/(2n))|)\to e^{|\Ima z|}$. The truncations converge locally to $Q$ by the same ellipse estimate. Hence a subsequence converges to a member of $\B$, proving the lower bound and attainment.

The minimum is positive. Otherwise $F$ would be entire of type at most one. Then $f$ would be entire with $|f(z)|\le C e^{2\sqrt{|z|}}$, so $|f^{(l)}(0)|^{1/l}\to0$ by Cauchy's estimate on $|z|=l^2$. This contradicts \eqref{I:lap} by restricting the differentiated integral to a compact subinterval of $(0,\infty)$ of positive measure and letting $t\downarrow0$.

\smallskip\noindent\emph{Prescribing the error.}
For $n>m+1$ take the best approximation of
\[
              f(2n^2(1-q))+a_n q^n,\qquad -1\le q\le1,
\]
by a polynomial $p_{n-1}$ of degree below $n$. At $E=B(F)$ use $a_n=0$. For $E>B(F)$ choose $a_n>0$ to make the error $E$ for all sufficiently large $n$. The distance is continuous in $a_n$, starts below $E$ and tends to infinity. In either case call the residual $r_n$ and its norm $E_n$, so $E_n\to E$. The approximant to $F$ is $p_{n-1}(q)-a_n q^n$.

On the open interval the $n$th and $(n+1)$st derivatives of $r_n$ in $q$ are strictly positive. Hence its $n+1$ alternating contacts $q_0<\cdots<q_n$ include both endpoints by Rolle's theorem, and $g=r_n/E_n$ takes the values $(-1)^{n-i}$ at $q_i$ by the sign of its $n$th divided difference. With $b_{l,i}=-\cos(i\pi/l)$ we have
\begin{equation}\label{I:boxes}
 b_{n,i}\le q_i,\qquad q_i\le b_{n-1,i}\quad(0\le i\le n-1).
\end{equation}
Indeed if $q_i<b_{n,i}$, evaluate the divided difference of $g-T_n$ on
$q_0,\ldots,q_i,b_{n,i},\ldots,b_{n,n}$, where $T_l(\cos v)=\cos(lv)$. All its terms are nonpositive, contradicting strict positivity in order $n+1$. If $q_i>b_{n-1,i}$ use $g+T_{n-1}$ on $b_{n-1,0},\ldots,b_{n-1,i},q_i,\ldots,q_{n-1}$ in order $n$.

In order of increasing $x\ge0$ the contacts $x_{nj}$ therefore satisfy
\[
 2n\sin\frac{(j-1)\pi}{2(n-1)}
 \le x_{nj}\le 2n\sin\frac{j\pi}{2n}\qquad(1\le j\le n).
\]
Along a common subsequence the approximants converge locally in the plane and $x_{nj}\to y_j$ for each fixed $j$. Opposite signs keep successive limits distinct. The limiting residual $R$ satisfies \eqref{I:test} in the stated orientation.

\section{The derivative and the contact product}
Put $\Z=\{0,\pm y_1,\pm y_2,\ldots\}$ and
\[
                 S(z)=z\prod_{j\ge1}(1-z^2/y_j^2).
\]
The interval bounds imply $|S(z)|\le (1+|z|^2/y_1^2)\sinh |z|$. In particular $S$ has type at most one.

\begin{maintheorem}\label{I:law}
For the solution just constructed there is a constant $c\ge0$, zero at the minimum, such that
\begin{equation}\label{I:der}
 -R'(x)=2 S(x)\big(c+I(x^2)\big)\quad(x>0),\qquad
 I(u)>0,\qquad \lim_{u\to\infty}u I(u)\in(0,\infty).
\end{equation}
More precisely, if $T$ is the sum of independent exponential random variables of rates $y_j^2$, $j\ge1$, then
\[
 I(u)=\int_0^\infty \mathbb E\big[e^{-u(s-T)}\mathbf1_{\{T<s\}}\big]\dd\nu(s).
\]
Thus consecutive contacts bound intervals of strict monotonicity.
\end{maintheorem}

\begin{proof}\markpf{law}
In $t=x^2$ the derivative of $r_n$ vanishes at $t_j=x_{nj}^2$ for $1\le j<n$. Interpolate $f'$ at these nodes. The derivative of the term $a_n q^n$ contributes just its leading coefficient times $\prod_{1\le j<n}(t-t_j)$ to the interpolation remainder. Consequently
\[
 -\frac{d r_n}{dt}=
 \prod_{1\le j<n}(1-t/t_j)\big(c_n+I_n(t)\big),\qquad
 c_n=\frac{na_n\prod_{1\le j<n}t_j}{(2n^2)^n}.
\]
Here $I_n$ has the asserted integral formula with $T_n$ the sum of exponentials of rates $t_j$. To see it, multiply the order $n-1$ divided difference of $e^{-s t}$ at $t,t_1,\ldots,t_{n-1}$ by $(-1)^{n-1}\prod t_j$. Its Laplace transform in $s$ at $v>0$ is
\[
             \frac1{v+t}\prod_{1\le j<n}\frac{t_j}{v+t_j}.
\]
This is the transform of the truncated expectation. Formula \eqref{I:lap} expresses $-f'$ modulo polynomials of degree below $m$ as the integral of $e^{-st}$ with its Taylor polynomial through degree $m-1$ removed for $s<1$. Divided differences discard those terms. Continuity gives the identities also at repeated nodes.

Couple the sums by using common unit exponentials divided by their respective rates. Since $x_{nj}\ge 2(j-1)$ and $x_{n1}\to y_1>0$, we have $T_n\to T$ in $L^1$, and the products converge locally. The densities $p_n$ of $T_n$ and $p$ of $T$ satisfy, for every fixed integer $M$ and all sufficiently large $n$,
\[
             p_n(s),p(s)\le C_M\min(s^M,e^{-\delta s}) .
\]
For the power bound convolve the first $M+1$ densities. For the exponential bound retain the first density and use a uniform exponential moment of the remaining sum at a small $\delta>0$. The infinite sum has continuous density, positive on $(0,\infty)$, since the tail has positive probability of being arbitrarily small. For $u\ge1$,
\[
 u\int_0^s e^{-u(s-v)}p_n(v)\dd v
 \le C_M\min(s^M,e^{-\delta s/2})
\]
after reducing $\delta<1$. For each fixed $0<u<1$ the same estimate holds with changed constants. Thus \eqref{I:lap} gives $I_n(u)\to I(u)$ and $uI(u)\to\int p(s)\dd\nu(s)>0$. Evaluating the derivative at one $0<x<y_1$ gives convergence of $c_n$. This proves \eqref{I:der}.
\end{proof}

\section{Which endpoint attracts the contacts?}
The derivative in \eqref{I:der} is bounded at infinity since $H-Q$ is bounded on the line. In particular the contacts are uniformly separated. The constant $c$ decides whether $S$ is bounded on the line or grows quadratically between its zeros.

\begin{lemma}\label{I:size}
Put $d=0$ if $c>0$ and $d=2$ if $c=0$. Uniformly for $z\in\CC$,
\begin{equation}\label{I:sizeeq}
 |S(z)|\asymp (1+|z|)^d e^{|\Ima z|}
                   \min(1,\dist(z,\Z)).
\end{equation}
\end{lemma}
\begin{proof}
On the real axis $S(x)=O((1+|x|)^d)$ by \eqref{I:der}. Division by $(z+i)^d$ in the upper half-plane and the Phragm\'en--Lindel\"of theorem give the upper bound without the distance factor, and reflection gives the lower half-plane version. Equivalently one can first subtract the principal part at $-i$ and use Bernstein's inequality. Cauchy's estimate inserts the distance factor.

In a fixed horizontal strip, consider $S(x+z)/(1+|x|)^d$ as $|x|\to\infty$. This is a normal family with no identically zero limit. Indeed some pair of consecutive contacts lies within $4\pi$ of $x$ and $|R'|$ reaches at least $E/\pi$ between them. Apply \eqref{I:der}. Every limit has only simple real zeros by separation and Hurwitz's theorem. This proves the matching lower bound in the strip by compactness, dividing out the nearest simple zero when the distance tends to zero.

For $z=x+iy$, $y\ge1$, logarithmic differentiation gives
\[
 \partial_y\log |S(z)|=\sum_{s\in\Z}\frac{y}{(x-s)^2+y^2}=1+O(1/y).
\]
Indeed the counting measure differs from $\dd t/\pi$ by the derivative of a bounded function, and the kernel has variation $2/y$. Integration from $1$ to $y$ shows that $(z+i)^d e^{-iz}/S(z)$ grows at most polynomially on $y\ge1$. It is bounded on the boundary and hence throughout by Phragm\'en--Lindel\"of. This proves \eqref{I:sizeeq}.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{I:answer} and~\ref{I:class}]\markpf{answer}
Suppose $c=0$. For any bounded-on-the-line $h\in\B$, the residue theorem and \eqref{I:sizeeq} give
\begin{equation}\label{I:sum}
                         \sum_{s\in\Z}\frac{h(s)}{S'(s)}=0 .
\end{equation}
Integrate $h/S$ on squares of half-side tending to infinity halfway between successive positive contacts. The integrand is $O(|z|^{-2})$ there, and $|S'(s)|\asymp(1+|s|)^2$. Since $S'(y_j)$ has sign $(-1)^j$, an improvement on $H$ would give a bounded difference $h$ with every summand strictly positive. Thus $c=0$ precisely at the minimum.

At $c>0$, divide $S(ir)$ by $i\sinh r$ for $r>0$. Every product factor in the ratio increases to $(j\pi/y_j)^2$, and the ratio is bounded by \eqref{I:sizeeq}. At $c=0$, divide $i(1+r^2/y_1^2)\sinh r$ by $S(ir)$ instead. Now the factors increase to $(y_j/((j-1)\pi))^2$ for $j\ge2$. Taking logarithms proves both summability assertions.

The spacing of consecutive contacts satisfies
\begin{equation}\label{I:spacing}
                       y_{j+1}-y_j\ge\pi-O(1/j).
\end{equation}
Write $b=(y_{j+1}+y_j)/2$ and multiply $Q-H$ by $\sin v/v$ with $v=A(x-b)/b$ for a large fixed $A$. For $|x-b|\ge b/2$ the product is bounded by $2\|Q-H\|_\infty/A<E$. Elsewhere its modulus is at most $E+O(b^{-4})$, with opposite values of modulus $E+O(b^{-2})$ at the two contacts. The product has type at most $1+A/b$. For a real entire function of type $\sigma$ bounded by one on the line, its arccosine is $\sigma$-Lipschitz. Indeed apply the sharpened Bernstein inequality for trigonometric polynomials to a degree-$N$ Chebyshev truncation on $[-L,L]$ composed with $L\cos\theta$, with $N/L\to\sigma+\epsilon$. The ellipse estimate above gives uniform convergence there. Normalize by one plus the truncation error, let $L\to\infty$ at fixed arguments and then let $\epsilon\downarrow0$. Applying this bound to the normalized product proves \eqref{I:spacing}.

For the left deviations, a value at least $\epsilon$ persists above $\epsilon/2$ on $[j,(1+\delta)j]$ for small fixed $\delta>0$ by \eqref{I:spacing}. For right deviations use $[(1-\delta)j,j]$. Infinitely many such values would contradict summability by choosing disjoint intervals. Finally every subsequential limit of $(-1)^j R(y_j+x)/E$ on bounded real intervals is the restriction of a bounded-on-the-line entire function of type at most one, by translating $Q-H$. It takes values $(-1)^l$ at $l\pi$ for each integer $l$. Equality in the arccosine bound on each interval forces $\cos x$. This gives the two asserted asymptotics.

For uniqueness, take two real even solutions at the same level, with lists $y_j,\tilde y_j$. Their difference $h$ is bounded on the line and has a double zero at zero. It has at least one zero between $y_j$ and $\tilde y_j$, endpoints included, since the residuals attain the same signed bound. Adjacent intervals for these zeros can meet only at opposite contacts, where the difference is nonzero. Hence there are positive zeros $z_j\le j\pi$ and their negatives. Unless $h=0$, Jensen's formula after removing the zero at the origin gives
\[
 2\log r+2\sum_{j\pi<r}\log\frac r{j\pi}\le 2r/\pi+O(1).
\]
The left side is $2r/\pi+\log r+O(1)$ by Stirling's formula. For any real solution its even part has the same contacts. The odd part therefore vanishes to order at least two at every nonzero contact by stationarity. The same zero count forces it to vanish identically. Taking real parts handles the criterion for complex solutions.
\end{proof}

\section{The measure at the minimum}
A finite measure has a Fourier gap here if its Fourier transform vanishes on $(-1,1)$. Such a measure annihilates every bounded-on-the-line $h\in\B$. Indeed multiply $h((1-2\epsilon)x)$ by $\phi(\epsilon x)$, where $\phi$ is Schwartz with smooth Fourier transform supported in $(-1,1)$ and $\phi(0)=1$. By Paley--Wiener the product has Fourier support inside the gap. Apply Fourier inversion and then dominated convergence.

\begin{maintheorem}\label{I:dual}
In the orientation of Theorem~\ref{I:class}, at the minimum the unique measure of variation one with a Fourier gap and $\int R\dd\mu=E$ is
\[
 \mu=\frac1W\sum_{s\in\Z}\frac{\delta_s}{S'(s)},\qquad
 W=\sum_{s\in\Z}|S'(s)|^{-1}<\infty.
\]
Every bounded-on-the-line $h\in\B$ satisfies
\begin{equation}\label{I:interp}
 h(z)=S(z)\sum_{s\in\Z}\frac{h(s)}{S'(s)(z-s)}
\end{equation}
with locally uniform convergence after removal of singularities. For real $v\in C_0(\RR)$,
\[
             \left.\frac{d}{dt} B(F+tv)\right|_{t=0}=\int v\dd\mu .
\]
\end{maintheorem}
\begin{proof}\markpf{dual}
Use \eqref{I:sum} on the exponentials to see the gap, and on $(h(x)-h(z))/(x-z)$ to obtain \eqref{I:interp}, using the residue formula for $1/(S(x)(x-z))$ on the same squares. Any norming measure lives on $\Z$. Testing on $S(z)/((z-a)(z-b))$ for distinct $a,b\in\Z$ forces its masses times $S'$ to coincide. Normalization fixes the factor.

For the last assertion, $B(F+tv)$ equals the distance of $F-Q+tv$ in $C_0$ to the closure of inverse transforms of smooth functions supported inside the gap. Indeed this distance bounds $B$ from above, and its dual measures annihilate all bounded members of $\B$, giving the reverse bound. By Hahn--Banach the distance is the maximum over the weak-star compact ball of real gap measures of variation at most one. Maximizers converge weak-star to $\mu$ as $t\to0$ by uniqueness. Testing both maxima with each other's measures proves the formula.
\end{proof}

\begin{corollary}\label{I:complex}
The complex solutions at $E>B(F)$ are $H+i b S$ for the real solution $H$ and all real $b$ in a bounded closed interval of positive length centred at zero. At the minimum only $H$ occurs.
\end{corollary}
\begin{proof}\markpf{complex}
The imaginary part continued as a real entire function vanishes at every listed contact. Its quotient by $S$ is constant by \eqref{I:sizeeq} and the maximum principle on the same squares, and zero when $d=2$. When $d=0$, \eqref{I:der} gives $|R'|\ge 2c|S|$ on each positive interval. Integrating from either endpoint and using \eqref{I:sizeeq} gives $E^2-R^2\gtrsim\dist(x,\Z)^2\gtrsim |S(x)|^2$ by separation and bounded spacings. Thus the admissible interval has radius $\inf_{x\notin\Z}\sqrt{E^2-R(x)^2}/|S(x)|>0$.
\end{proof}

\begin{research}\label{question-1}
For a power target, which perturbations of the contact windows in \eqref{I:test} still force uniqueness at a prescribed error? In particular, characterize the sequences of displacements of their endpoints that separate the minimizing level from every larger level without prescribing the contact locations.
\end{research}

\section{The transition near the minimum}
Write $B=B(F)$ and distinguish levels by subscripts. For fixed $j$, $y_j(E)\to y_j(B)$ as $E\downarrow B$ by normal families and uniqueness. Thus the opposite endpoint limits of Figure~\ref{I:picture} arise at indices tending to infinity. Their transition can be computed from the norming measure alone.

\begin{maintheorem}\label{I:trans}
Under the hypotheses of Theorem~\ref{I:class}, put $s_j=y_j(B)$ and
\[
             C_F=2B\lim_{j\to\infty}s_j^2|\mu(\{s_j\})|.
\]
The limit exists and is positive. As $E\downarrow B$, uniformly over all positive integers $j$,
\begin{equation}\label{I:profile}
 y_j(E)-s_j=2\arctan\!\left(\frac{j\pi(E-B)}{C_F}\right)+o(1).
\end{equation}
For the powers in Theorem~\ref{I:answer} and the logarithmic powers $x^{2k}\log|x|$ with $\alpha=2k$ one has $C_F=2\alpha B$. At each fixed level in Theorem~\ref{I:class} the endpoint deviations are $O_E(1/j)$.
\end{maintheorem}

\smallskip\noindent\emph{Two meromorphic quotients.}
Write $R_E=G_E+u$ with $G_E=Q-H_E$ and $u=F-Q$ as in Section~I.2. Between contacts write $R_E=E\cos\theta_E$ with $\theta_E$ increasing from zero, so $\theta_E(y_j(E))=j\pi$. Each nonzero contact is quadratic by \eqref{I:der}, hence $\theta_E'$ is positive and continuous on $(0,\infty)$. The phase will only be used on the real axis.

For large real $x$ the quantities $-R'_E/(2S_E)$ and $(E^2-R_E^2)/(4S_E^2)$ determine $\theta_E'$ by division and a square root. Replacing $R_E$ by the entire function $G_E$ introduces poles. Their coefficients decrease rapidly because $u$ does. This gives expansions at infinity which we can also evaluate on the imaginary axis.

\begin{lemma}\label{I:phaselem}
Put $K=K_E=\lim_{v\to\infty}v I_E(v)$ and $c=c_E$ from \eqref{I:der}. At $E>B$ write $Y=\sqrt{K/c}$. Then $K_E\to K_B>0$ and $Y\to\infty$ as $E\downarrow B$. For some real $A_E=O(1/Y)$,
\begin{equation}\label{I:speed}
 \theta_E'(x)=1-\frac{A_E}{2K^2(1+x^2/Y^2)}+O(x^{-2}),\qquad
 \theta_B'(x)=1+O(x^{-2})
\end{equation}
uniformly for large $x$ and $E$ close to $B$ from above.
\end{lemma}

\begin{proof}
The convergence of contacts and the exponential coupling in Theorem~\ref{I:law} give $I_E(v)\to I_B(v)$ for fixed $v>0$. They also give $vI_E(v)\to K_B$ jointly as $E\downarrow B$ and $v\to\infty$, and $K_E\to K_B$. Indeed the densities of the sums converge locally uniformly by convolving the first two exponential densities with the weakly convergent remaining laws. These first convolutions are uniformly Lipschitz, and the power and exponential bounds in that proof are uniform. The exponential averaging kernel thus gives the joint limit by dominated convergence. Evaluation of \eqref{I:der} inside the first interval gives $c\to0$.

In this range the following version of \eqref{I:sizeeq} is uniform, including at the minimum.
\[
 |S_E(z)|\asymp \frac{1+|z|^2}{1+c|z|^2}\,e^{|\Ima z|}\min(1,\dist(z,\Z_E)).
\]
Indeed \eqref{I:der} and the joint limit give the real upper bound, since $G_E$ is uniformly bounded on the line. In the upper half-plane divide by $(z+i)^2/(1-i\sqrt c\,z)^2$ and use the Bernstein bound there. In the strip proof of Lemma~\ref{I:size}, normalize translates by $(1+x^2)/(1+cx^2)$. Separation is uniform by the derivative bound away from zero and compact convergence. The same lower bound for $|R_E'|$ somewhere between two contacts keeps each limit nonzero. The counting discrepancy is uniformly bounded, so the reciprocal argument of that lemma with the same rational factor finishes the estimate.

Consider the even meromorphic functions
\[
       L=-\frac{G_E'}{2S_E},\qquad
       J=\frac{E^2-G_E^2}{4S_E^2}.
\]
They are uniformly bounded outside disjoint fixed-radius discs around the contacts. The coefficients of their principal parts there are $O_N((1+|s|)^{-N})$ for every $N$, uniformly in $s\in\Z_E$. At nonzero contacts use $G_E=R_E-u$, stationarity and the rapid decay of $u,u'$ together with the product estimate and Cauchy's bounds on the discs. At zero use the circle bound. Subtracting the principal parts leaves bounded entire functions, hence constants.

Expanding the partial fractions through degree five in $1/z$ now gives
\begin{equation}\label{I:jets}
 L(z)=c+K/z^2+O(|z|^{-4}),\qquad
 J(z)=d+b/z^2+a/z^4+O(|z|^{-6}).
\end{equation}
These estimates hold on the imaginary axis and on the real axis with $G_E$ replaced by $R_E$ in the quotients. Indeed for $|s|\le |z|/2$ use the geometric expansion, and for the remaining poles use rapid decay, omitting the nearest principal part inside its disc. On the real diameter the change back to $R_E$ cancels that part with a rapidly decreasing remainder. To see this, divide $S_E$ by $z-s$ first. Its reciprocal and its first two derivatives are uniformly bounded on a smaller disc. Taylor expansion of the numerator change times the corresponding reciprocal power to order one for $J$ and order zero for $L$ gives the claim. Evenness removes odd powers. The real formula \eqref{I:der} identifies the first two coefficients of $L$.

On the imaginary axis $\partial_t\log|S_E(it)|=1+O(1/t)$ as in Lemma~\ref{I:size}. Integrating $G_E'=-2S_E L$ gives
\[
 \frac{G_E(ir)}{S_E(ir)}
 =-2i\{c-K/r^2+O(c/r+r^{-3})\}.
\]
Indeed the part below $r/2$ is exponentially small after division. At $t=r-v$ in the remaining part the product ratio is $e^{-v}(1+O(v/r))$ by the logarithmic derivative estimate. Hence
\[
            J(ir)=(c-K/r^2)^2+O((c+r^{-2})^2/r).
\]
This gives $d=c^2$ and at $B$ gives $b=0$, $a=K_B^2$. For $E>B$ compare with \eqref{I:jets} at $r=Y$ and $r=2Y$. At the first radius the main square vanishes. We obtain
\[
 A_E:=a-K^2=O(Y^{-1}),\qquad
                (b-2cK)Y^2=A_E+O(Y^{-2}).
\]
On the real axis multiply $J$ by $x^4$. Its expansion for the residual is
\[
 K^2(1+x^2/Y^2)^2+A_E(1+x^2/Y^2)
                 + O(x^{-2}+x^2/Y^4).
\]
Dividing $x^2 L$ by the positive square root gives \eqref{I:speed}. The same expansions at any fixed $E>B$ give $\theta_E'=1+O_E(x^{-2})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{I:trans}]\markpf{trans}
The endpoint limits and integrability in \eqref{I:speed} give $\theta_B(x)-x\to\pi$ and $\theta_E(x)-x\to0$ for $E>B$, with error $O_E(1/x)$. In the latter case integration from $x$ to infinity gives the uniform formula
\[
 \theta_E(x)-x=\frac{A_E Y}{2K^2}\arctan(Y/x)+O(1/x).
\]
The coefficient tends to $2$. First let $E\downarrow B$ at fixed large $x$, using compact convergence of the phases, then send $x\to\infty$. Thus for $x\to\infty$ with $x/Y\to t\in[0,\infty]$,
\begin{equation}\label{I:limitangle}
              \theta_B(x)-\theta_E(x)\longrightarrow 2\arctan t .
\end{equation}

\smallskip\noindent\emph{Determining the scale from the optimal measure.}
Write $w=1/W$, $m_j=|\mu(\{s_j\})|$. Since $|R_B''(s_j)|=B\theta_B'(s_j)^2$, \eqref{I:der} and \eqref{I:speed} give
\[
 m_j\sim\frac{2wK_B}{B s_j^2},\qquad C_F=4wK_B .
\]
Put $\epsilon=E-B$ and $\delta_j=\theta_B(s_j)-\theta_E(s_j)$. Annihilation of $h=R_E-R_B$ gives
\begin{equation}\label{I:excess}
             \epsilon=2E\sum_{j\ge1}m_j(1-\cos\delta_j).
\end{equation}
On $\eta Y\le s_j\le MY$ for fixed $0<\eta<M$, multiply by $Y$ and use \eqref{I:limitangle}. Riemann summation gives the contribution
\[
              \frac{4wK_B}{\pi}\int_\eta^M
                         \frac{1-\cos(2\arctan t)}{t^2}\dd t
\]
in the limit. In particular $\epsilon\gtrsim Y^{-1}$. The unscaled tail beyond $MY$ costs $O(1/(MY))$.

For the range $j<\eta Y$, \eqref{I:excess} gives $\sum_{s\in\Z_B}|h(s)/S_B'(s)|\le2\epsilon/w$. Differentiate \eqref{I:interp} at $s_j$. The term at that node has coefficient $S_B''(s_j)/2$ multiplying $h(s_j)/S_B'(s_j)$, and the other coefficients are $S_B'(s_j)/(s_j-s)$. Thus
\[
              \sum_{j\ge1}\frac{|h'(s_j)|^2}{(1+j)^4}\le C\epsilon^2.
\]
In fact \eqref{I:sizeeq} and Cauchy's estimate bound the divided diagonal by $C$, while separation gives
\[
 \sup_{s\in\Z_B}\sum_{j:\,s_j\ne s}
    \frac{|S_B'(s_j)|^2}{(1+j)^4|s_j-s|^2}
    \le C\sum_{l\ge1}l^{-2}.
\]
The triangle inequality in $\ell^2$ thus bounds the norm by $C\sum_s|h(s)/S_B'(s)|$. Take $N=\lfloor\epsilon^{-2/5}\rfloor=o(Y)$. For $j\le2N$ the angles $\delta_j$ tend uniformly to zero by \eqref{I:limitangle} and compact convergence. The phase derivatives at $s_j$ stay bounded below by \eqref{I:speed} and quadratic contact on compact sets. Hence $|\delta_j|\le C|h'(s_j)|$ there and
\[
          \sum_{j\le 2N}\delta_j^2/j^2=O(N^2\epsilon^2)=o(\epsilon).
\]
Some $l\in[N,2N]$ satisfies $\delta_l^2/N=o(\epsilon)$. Integrating \eqref{I:speed} from $s_l$ gives $|\delta_j|\le|\delta_l|+C(1/N+j/Y)$ for $j>2N$. Squaring and summing with weights $j^{-2}$ up to $s_j\le\eta Y$ proves the claimed bound since $N^{-3}=o(\epsilon)$.

It follows first that $\epsilon=O(1/Y)$ and then, letting $\eta\downarrow0$, $M\to\infty$, that $Y\epsilon\to4wK_B$, since the integrand reduces to $2/(1+t^2)$. Apply \eqref{I:limitangle} at $x=y_j(E)$ and use $\theta_B'(x)\to1$. Every sequence of indices has a subsequence with fixed index or $j\to\infty$ and $j/Y$ convergent in $[0,\infty]$. These cases prove \eqref{I:profile} uniformly.

For the powers and logarithmic powers, $R_B(bx)-b^\alpha R_B(x)$ is bounded entire of type at most one for $0<b<1$, since the extra term under logarithmic dilation is polynomial. Hence
\[
 B(1-b^\alpha)=2B\sum_{j\ge1}m_j
        [1-\cos(\theta_B(s_j)-\theta_B(bs_j))].
\]
Put $h=1-b$ and $t_j=hs_j$. On compact subintervals of $(0,\infty)$ the phase differences converge uniformly to $t_j$, since $\theta'_B(x)\to1$. Also $s_{j+1}-s_j\to\pi$ and $s_j^2m_j\to 2wK_B/B$. After division by $h$ the $j$th summand is bounded by $Ch\min(1,t_j^{-2})$. Separation bounds the two omitted tails $t_j<\delta$ and $t_j>M$ by $O(\delta+M^{-1})$. Hence
\[
      \alpha B=\frac{4wK_B}{\pi}\int_0^\infty
                       \frac{1-\cos t}{t^2}\dd t=2wK_B .
\]
This gives $C_F=2\alpha B$.
\end{proof}

\begin{research}\label{question-2}
Fix $k\ge3$ and $c_j>0$. For $\sum_j c_j|x-a_j|$, can one describe directly in the parameters $a_1<\cdots<a_k$ the regions on which the affine dimension of the norming measures is constant? Is there a locally finite real analytic stratification of this parameter space with that property?
\end{research}
\par\endgroup

\clearpage
\begingroup
\piece{II}{Variation of the bandwidth and all odd orders}{unitII}
\definecolor{ink}{RGB}{26,69,101}
\definecolor{sea}{RGB}{24,101,91}
\definecolor{rust}{RGB}{155,58,35}
\newcommand{\dd}{\,d}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\pf}[1]{\hyperref[II:proof:#1]{p.\,\pageref*{II:proof:#1}}}
\newcommand{\markpf}[1]{\phantomsection\label{II:proof:#1}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,ink!85,semithick}}

\newcommand{\B}{\mathcal B}
\newcommand{\Z}{\mathcal Z}
\newcommand{\E}{\mathcal E}
\newcommand{\ii}{\mathrm i}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sgn}{\operatorname{sgn}}

\section{The gain from additional bandwidth}
For $\sigma>0$ let $E_\sigma(F)$ be the least uniform error on $\RR$ in approximating $F$ by entire functions of exponential type at most $\sigma$. We consider real continuous $F$. At the type $\sigma$ in question assume
\begin{equation}\label{II:class}
 F=Q+u,\qquad \operatorname{type}Q<\sigma,\qquad
             u(x)=O_N((1+|x|)^{-N})\quad\text{for every }N,
\end{equation}
where $Q$ is real entire. There is no smoothness requirement on $u$.

For example, \eqref{II:class} holds at every positive type if $F$ is smooth outside a compact interval and $F^{(l)}(x)=O_l(|x|^{a-l})$ there for some $a$ and all $l\ge0$. This includes sums of shifted powers and splines. For a single absolute power with positive error, scaling gives a linear gain. Even a compactly supported function can give a different order when the initial approximant is just a cosine.
\begin{maintheorem}\label{II:law}
Fix any $\sigma>0$ with \eqref{II:class} and $E_\sigma(F)>0$. For some odd integer $p=2n+1\ge1$ and numbers $0<M_*,M^*<\infty$, as $t\downarrow0$,
\begin{align}
 1-\frac{E_{\sigma(1+t)}(F)}{E_\sigma(F)}
    &\sim c_p M_* t^p,\qquad c_p=\frac{(n!)^2}{(2n)!(2n+1)!},\label{II:gain}\\
 \frac{E_{\sigma(1-t)}(F)}{E_\sigma(F)}-1&\sim M^*t.\label{II:cost}
\end{align}
Every positive odd order occurs for a compactly supported $F$. The error has both one-sided derivatives at every such type and decreases strictly there. The set of types with $p>1$ is at most countable.
\end{maintheorem}

To compute the constants replace $F$ by $F(\,\cdot\,/\sigma)/E_\sigma(F)$. Henceforth $\sigma=E_1=1$. Write $P$ for the best approximant, $R=F-P$ and $\Lambda=\{x:|R(x)|=1\}$. A norming measure $\mu$ is a real measure of variation one satisfying
\[
             \widehat\mu(v)=\int e^{-ivx}\,d\mu(x)=0\quad(|v|<1),
             \qquad R\,d\mu=d|\mu|.
\]
On the tails the contacts form groups $C_k$ near $l_k=k\pi-\phi$ for a common phase $\phi$. Each group has diameter $O_N(|k|^{-N})$ for every $N$. For every $\mu$ there is an odd $j\ge1$ for which
\begin{equation}\label{II:mass}
     |\mu|(C_k)\sim M_j(\mu)|l_k|^{-j-1}
       \quad (|k|\to\infty),\qquad M_j(\mu)>0.
\end{equation}
Then $p$ is the largest such $j$, $M_*$ is the least $M_p$ at this order and $M^*$ is the largest $M_1$, taking $M_1=0$ for faster decay.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.99cm,y=1cm]
\foreach \a/\N/\lab/\txt in {0/2/1/{t},4.93/4/3/{t^3/12},9.86/6/5/{t^5/720}}{
\begin{scope}[shift={(\a,0)},x=.44cm,y=.77cm]
\fill[sea!6] (-1.57,-1) rectangle (1.57,1);
\draw[ink!48,densely dashed] (-5,1)--(5,1) (-5,-1)--(5,-1);
\draw[ink!40] (-5,0)--(5,0);
\draw[ink,thick,samples=85,domain=-5:5]plot(\x,{cos(\x r)});
\draw[white,line width=2.6pt,domain=-1.57:1.57,samples=37]plot(\x,{cos(\x r)});
\draw[ink,dashed,domain=-1.57:1.57,samples=37]plot(\x,{cos(\x r)});
\draw[sea,very thick](-1.5708,0) --(-1.30,1)
\foreach \j in {1,...,\N}{ -- ({-1.30+2.60*\j/\N},{(-1)^\j})} --(1.5708,0);
\foreach \j in {0,...,\N}\fill[rust]({-1.30+2.60*\j/\N},{(-1)^\j})circle(1.8pt);
\foreach \j in {-1,1}\fill[ink]({\j*pi},-1)circle(1.7pt);
\node at (0,1.58){$p=\lab$};
\node at (0,-1.66){$c_p t^p=\txt$};
\end{scope}}
\draw[ink,thick] (1,-2.08)--(1.6,-2.08)node[right,black]{$\cos x$ on the tails};
\draw[sea,very thick] (5.9,-2.08)--(6.5,-2.08)node[right,black]{residual};
\fill[rust](9.6,-2.08)circle(1.8pt);\node[right]at(9.85,-2.08){inner contacts};
\end{tikzpicture}
\caption{Keep the same approximant $-\cos x$ and take $F=R-\cos x$ with the indicated residual $R$. Each additional pair of alternating contacts raises the order by two. The labels give the relative improvement divided by the tail constant $M_*$ to leading order.}\label{II:models}
\end{figure}

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
Result & What determines it & Proof\\\midrule
\ref{II:law} & Both changes of error and the sharp constants & \pf{law}\\
\ref{II:duality} & Contact signs and extreme measures, with Corollary~\ref{II:dim} & \pf{duality}\\
\ref{II:limit} & The limiting oscillation at distances of order $1/t$ & \pf{limit}\\
\ref{II:knots} & Smoothness, repeated signs and the sharp order for splines & \pf{knots}\\
\ref{II:selection} & Perturbations at every scale and all limiting measures & \pf{selection}\\\bottomrule
\end{tabularx}
\end{center}

The middle panel of Figure~\ref{II:models} has five inner contacts. Increasing the frequency of $\cos x$ by $t$ introduces the factor $e^{itx}$. For real $z=tx$, a quotient of two linear polynomials preserves the modulus and cancels the terms of degrees one and two,
\[
           e^{iz}\frac{1-iz/2}{1+iz/2}=1+\frac{iz^3}{12}+O(z^4).
\]
The same quotient describes the limiting oscillation when $tx$ stays away from zero. Theorem~\ref{II:limit} gives this assertion for every order. For best entire approximation of powers and of the sign function see \cite{lub,ey}.

\section{The Cauchy transform on the two tails}
Write $\B$ for the entire functions of type at most one bounded on the line. To see the example following \eqref{II:class}, take a real Schwartz function $\psi$ whose Fourier transform equals one near zero and has support in $[-b,b]$, $b<1$. After normalization take $Q=F*\psi$. In the convolution, expand $F(x-t)$ in powers of $t$ for $|t|\le|x|/2$ and use rapid decrease of $\psi$ elsewhere. Since all positive moments vanish we get \eqref{II:class}, with every derivative of $u$ rapidly decreasing on the tails as well, by applying the same argument to derivatives after a smooth cutoff. In particular if $F=f_\pm$ is polynomial on the corresponding rays, for fixed $A$,
\begin{equation}\label{II:rapid}
 |Q^{(l)}(x+iy)-f_\pm^{(l)}(x+iy)|\le C_{l,N,A}(1+|x|)^{-N}\qquad (|y|\le A)
\end{equation}
there, by convolution of $F-f_\pm$ against the translated kernel. A nonpolynomial function with exact polynomial tails has positive error for every finite type by the identity theorem and attainment below.

Approximate $u$ by $\B$. A bounded minimizing sequence has a locally convergent subsequence by Bernstein's inequality, so a best approximant $P=Q-G$, $G\in\B$, exists and $R=u+G$. The distance is unchanged on restricting to $\B\cap C_0(\RR)$. Indeed for $H\in\B$ first dilate to $H((1-\varepsilon)x)$, increasing the error by at most $\|u-u((1-\varepsilon)\,\cdot)\|_\infty$, then multiply by $(\sin(\varepsilon x/2)/(\varepsilon x/2))^2$. The further cost tends to zero by the decay of $u$. Hahn--Banach and the Riesz representation theorem give a real measure of variation one attaining the distance with a Fourier gap, by testing with inverse transforms supported in the gap. Conversely every finite gap measure kills $\B$, by dilation and multiplication by a Schwartz cutoff of arbitrarily small Fourier support tending boundedly to one. Hence $R\,d\mu=d|\mu|$ for each norming measure.

For a finite measure $\nu$ put $C_\nu(z)=\int(z-s)^{-1}\,d\nu(s)$ and $D=C_\mu$. The gap and the divided difference of $H\in\B$ give
\begin{equation}\label{II:gap}
 D(z)=-i\int_1^\infty e^{izv}\widehat\mu(v)\,dv\quad(\Ima z>0),
 \qquad H D=C_{H\mu}.
\end{equation}
Indeed $(H(z)-H(s))/(z-s)$ belongs to $\B$ as a function of $s$. Thus $|D(z)|\le e^{-y}/y$ for $y=|\Ima z|>0$, and $D(iy)=o(e^{-y}/y)$ by continuity at $v=1$. Any two best approximants agree on $\supp\mu$ by equality in the norm bound, even for complex competitors. Their difference $H$ belongs to $\B$, whence $HD=0$. Poisson inversion gives $D\not\equiv0$, proving uniqueness.

\begin{lemma}\label{II:jet}
Put $A=G'D$ and $J=(1-G^2)D^2$. For every fixed $B>0$ both have complete expansions in inverse powers of $z$ as $|z|\to\infty$, uniformly for $\dist(z,\Lambda)\ge |z|^{-B}$. Their leading terms are
\[
             A(z)\sim a z^{-r},\qquad J(z)\sim a^2 z^{-2r}
                    \qquad (a\in\RR\setminus\{0\},\ r\ge2).
\]
\end{lemma}
\begin{proof}
At $s\in\Lambda$, write $\epsilon=R(s)$. For $h=|s|^{-N}$ the inequalities $\epsilon R(s\pm h)\le1$ and boundedness of $G''$ give
$\pm h\epsilon G'(s)\le C h^2+O_N(|s|^{-2N})$. Hence
\begin{equation}\label{II:near}
 |G(s)-\epsilon|+|G'(s)|=O_N(|s|^{-N}).
\end{equation}
By \eqref{II:gap}, $A=C_{G'\mu}$. Expansion of the kernel for $|s|\le|z|/2$ gives coefficients $\int s^lG'(s)\,d\mu(s)$ at $z^{-l-1}$. The other half costs $O_N(|z|^{B-N})$. The coefficient for $l=0$ vanishes by the gap.

The measure $\nu=G\mu$ is positive off a compact interval by \eqref{II:near} and has unbounded support since a nonzero compactly supported $\mu$ cannot have a gap. Some even moment of $\nu$ is nonzero or $+\infty$, since mass farther out eventually dominates the compact negative part. At the first such index $2k$,
\[
 (-1)^k y^{2k}(-y\Ima C_\nu(iy))
   =\int\frac{s^{2k}}{1+s^2/y^2}\,d\nu(s)
   \longrightarrow\int s^{2k}\,d\nu(s)
\]
by geometric division and monotone convergence on the tails. Thus $|G(iy)D(iy)|\ge c y^{-2k-1}$. If all coefficients of $A$ vanished, $G'/G=A/(GD)$ would be integrable along the upper imaginary ray beyond some height. This contradicts $|G(iy)|\ge c e^y y^{-2k}$.

To expand $J=D^2-C_{G\mu}^2$ choose $\delta>0$ so contacts less than $\delta$ apart have equal signs. Such a $\delta$ exists by uniform continuity of $R$. Write
\[
 K(s,t)=1-G(s)G(t),\qquad q(s,t)=\frac{G(s)-G(t)}{s-t},
 \qquad q(s,s)=G'(s).
\]
On contact pairs with $|s-t|<\delta$, both $K$ and $q$ are $O_N(|s|^{-N})$. For $q$ use \eqref{II:near} at order $2N$ if $|s-t|\ge|s|^{-N}$ and Taylor's formula at $s$ otherwise. Since $\int q(s,t)\,d\mu(t)=0$,
\begin{align*}
 b(s)&=\int_{|s-t|\ge\delta}\frac{K(s,t)}{s-t}\,d\mu(t)\\
 &=(1-G(s)^2)\int_{|s-t|\ge\delta}\frac{d\mu(t)}{s-t}
    -G(s)\int_{|s-t|<\delta}q(s,t)\,d\mu(t)=O_N(|s|^{-N}).
\end{align*}
Partial fractions on the separated pairs now give
\begin{equation}\label{II:double}
 J(z)=2C_{b\mu}(z)+
 \iint_{|s-t|<\delta}\frac{K(s,t)\,d\mu(s)\,d\mu(t)}{(z-s)(z-t)} .
\end{equation}
In the double integral the two variables differ by at most $\delta$. The part with $\max(|s|,|t|)>|z|/2$ costs $O_N(|z|^{2B-N})$. On the rest each kernel has its geometric expansion, with remainders integrable to every order by the bound for $K$.

On $|z-iy|\le y/2$, \eqref{II:gap} and the leading term of $A$ give
\[
 c y^{1-r}\le e^{-\Ima z}|G'(z)|\le C .
\]
The gradient estimate for the harmonic function $\log |G'|-\Ima z$ gives $G''(iy)/G'(iy)=-i+O(y^{-1}\log y)$. Consequently, for fixed sufficiently large $y_0$,
\[
 \frac{G(iy)}{G'(iy)}
   =o(1)+i\int_0^{y-y_0}\frac{G'(i(y-v))}{G'(iy)}\,dv
   \longrightarrow i\int_0^\infty e^{-v}\,dv=i .
\]
The ratio in the integral is bounded by $e^{-v/2}$ by the same logarithmic derivative estimate. Thus $J/A^2=(1-G^2)/(G')^2\to1$ on this ray, determining the leading term in \eqref{II:double}.
\end{proof}

\begin{lemma}\label{II:phase}
For some $\phi\in\RR$ the distant contacts form one nonempty compact set $C_k$ near each $l_k=k\pi-\phi$. Its sign is $(-1)^k$, its distance from $l_k$ is $O(|k|^{-1})$ and its diameter is $O_N(|k|^{-N})$ for every $N$. If $u$ has two continuous rapidly decreasing derivatives on the tails, these sets are singletons. There are unit complex values $Z_*(x)$ on the tails such that, for real $b_j$,
\begin{equation}\label{II:phaseexp}
 R(x)=\Rea Z_*(x),\qquad
 Z_*(x)=\exp\left(i\left[x+\phi+\sum_{j=1}^N b_jx^{-j}\right]\right)
             +O_N(|x|^{-N-1}).
\end{equation}
The corresponding cosine expansion holds for $G$ in every fixed strip, with all fixed derivatives.
\end{lemma}
\begin{proof}
For $|z|$ large and $\Ima z>|z|^{-B}$ take $\omega=A/\sqrt J$ with $\omega\to1$. The region is simply connected and Lemma~\ref{II:jet} gives a full expansion $\omega=1+c/z+O(z^{-2})$ with real coefficients. Put $Y=G'/\omega$. Then
\[
 G^2+Y^2=1,\qquad Y'=-\omega G,\qquad
 (G-iY)'=i\omega(G-iY).
\]
Hence $G\mp iY=e^{\pm i\theta}$ with $\theta'=\omega$. Integrating the expansion gives
\[
 \theta(z)=z+c\log z+\phi+\sum_{j=1}^N b_jz^{-j}+O_N(|z|^{-N-1}),
                   \qquad 0<\arg z<\pi .
\]
Indeed integrate the remainder of order $N+2$ first to infinity on the imaginary axis and then along a circular arc of length at most $\pi|z|$. This fixes the same constants for all $B$.

At $z=x+2i|x|^{-B}$, $G$ and $Y$ are real up to $o(1)$ by boundedness of the derivatives in a strip and $\omega\to1$. The two factors $G\mp iY$ are asymptotically conjugate and have product one. Thus $\Ima\theta\to0$ on both sides, giving $\Ima\phi=0$ and $\Ima\phi+\pi c=0$. In particular $c=0$. Taking $B>N+2$ extends the cosine expansion to the omitted strip by the derivative bound, then to the lower half by reflection. Cauchy's formula gives the differentiated expansions.

On the real tails $G'=-\sin(x+\phi)+O(|x|^{-1})$ and $G''=-\cos(x+\phi)+O(|x|^{-1})$. Thus $G'$ has one zero $\xi_k=l_k+O(|k|^{-1})$ within $\pi/4$ of each $l_k$, and none elsewhere. Lemma~\ref{II:jet} forces $\dist(\xi_k,\Lambda)=O_N(|k|^{-N})$ for every $N$, since $A$ cannot vanish outside those neighbourhoods of $\Lambda$. Conversely \eqref{II:near} places every distant contact in one of the intervals of radius $\pi/4$, where $|G''|\ge1/2$ and $|s-\xi_k|\le2|G'(s)|$. This proves the assertions about $C_k$, including uniqueness when $R''$ has the same strict sign as $G''$ there.

Choose $Z_*=R\pm i\sqrt{1-R^2}$ with the imaginary part of the sign of $-G'$, either sign at a zero. For the phase truncated at $2N+2$ the cosine differs from $R$ by $O(|x|^{-2N-3})$ and the derivative of the phase tends to one. The sine thus has the chosen sign unless it is $O(|x|^{-2N-3})$. Taking the square root costs at most half the exponent, giving \eqref{II:phaseexp}.
\end{proof}

\section{Counting signs and determining the measures}
Take a large interval $I$ whose endpoints lie in gaps between the sets $C_k$. Write $K=\Lambda\cap I$ and let $m$ be the number of grid indices between the two exterior sequences of indices, excluding those sequences. Thus $m$ counts the deleted points of the grid $k\pi-\phi$, independently of the choice of phase modulo $2\pi$. Split $K$ in order into $h+1$ maximal consecutive sets of constant sign. There are finitely many since the two signs are compact and separated on $K$. The first exterior contact at either end has sign opposite to the last inside that end.

\begin{maintheorem}\label{II:duality}
In Theorem~\ref{II:law} one has $p=h-m$. Take the point of each exterior $C_k$ nearest $I$ and call the resulting set $T$. There is a real entire $S$ positive on $I$ with simple zeros precisely $T$ and
\begin{equation}\label{II:prodS}
 |S(z)|\asymp (1+|z|)^{-m}e^{|\Ima z|}\min(1,\dist(z,T)).
\end{equation}
For each norming measure put $\lambda=S\mu$ and $C_\lambda(z)=\int (z-x)^{-1}\,d\lambda(x)$. The first nonzero moment index $\ell$ of $\lambda$ satisfies $m+1\le\ell\le h$, and $j=\ell-m$ in \eqref{II:mass}.

An extreme norming measure of order $j$ charges exactly one point in each sufficiently distant group. For every sufficiently large $I$ its support in $K$ has $m+j+1$ points. Conversely these support conditions imply extremality. The support signs alternate, and every odd order from $1$ to $p$ occurs among the extreme measures.

More explicitly, choose one point in each exterior group, forming a set $T$, and take $S=S_T$ as in \eqref{II:prodS}. For a measure supported on $K\cup T$ the equations for the gap are
\begin{equation}\label{II:lambda}
 \lambda=S\mu|_K,\quad \int x^l\,d\lambda=0\ (0\le l\le m),\qquad
 \mu\{s\}=\frac{C_\lambda(s)}{S'(s)}\ (s\in T).
\end{equation}
For norming measures one imposes the contact signs and unit variation. If $b$ points of $T$ are omitted, then $\ell+b\le h$ and extremality is equivalent to $\#\supp\lambda=\ell+b+1$. In particular $M_*$ is the minimum obtained by choosing one point in every sign set of $K$ and one in every exterior group.
\end{maintheorem}

\begin{proof}\markpf{duality}
For $s_k\in C_k$ and the set $J_0$ of $m$ deleted indices take
\[
 S_T(z)=\eta\,\frac{\sin(z+\phi)}{\prod_{k\in J_0}(z-l_k)}
            \prod_{k\notin J_0}\left(1+\frac{l_k-s_k}{z-l_k}\right),
 \qquad \eta=\pm1,\qquad S_T|_I>0 .
\]
Off fixed small discs about the grid, the sum of the absolute perturbations is $O(\log(2+|z|)/|z|)$ at infinity by $s_k-l_k=O(1/|k|)$. Inside each disc separate the corresponding factor. This gives \eqref{II:prodS} and $S_T'(s_k)\sim\eta s_k^{-m}(-1)^k$ uniformly in $T$. On $K$ the functions $S_T$ are bounded above and away from zero, and depend continuously on $T$ in the product topology.

\emph{The tail exponent.}
First choose the nearest points as in the statement. By \eqref{II:gap}, $S D=C_\lambda$ for $\lambda=S\mu$. On $C_k$ the zero of $S$ and the diameter bound give $\sup|S|=O_N(|k|^{-N})$ for every $N$. Thus $\lambda$ has all moments. Since $C_\lambda(iy)=o(y^{-m-1})$, its moments through $m$ vanish. Also $\lambda\ne0$ since $D\not\equiv0$. Going outwards, $S$ changes sign at the first point of each group. The rest of that group contributes to $\lambda$ with the sign of the last inner set at that end. This sign persists through the exterior groups since their contact signs alternate. A polynomial with a simple root between consecutive inner sign sets has degree $h$ and constant sign against $\lambda$. Hence $\ell\le h$.

Away from any fixed small discs about the grid the first nonzero moment gives
\begin{equation}\label{II:tailD}
 D(z)=\frac{M+o(1)}{z^{\ell-m+1}\sin(z+\phi)},\qquad
 M=\eta\int x^\ell\,d\lambda .
\end{equation}
Integrating around the disc about $l_k$ gives $\mu(C_k)\sim(-1)^k M l_k^{m-\ell-1}$. The prescribed signs at both ends force $M>0$ and $\ell-m$ odd. This proves \eqref{II:mass}.

\emph{Extension from a bounded interval.}
For support in $K\cup T$ with any choice of representatives, residues of $C_\lambda/S_T$ give \eqref{II:lambda}. Conversely, for $H\in\B$ integrate $HC_\lambda/S_T$ on large squares with vertical sides midway in grid gaps. On the boundary $HC_\lambda/S_T=O(|z|^{-2})$ by the moments in \eqref{II:lambda}. The integral around $K$ equals $2\pi i\int_K H\,d\mu$ by Cauchy's formula. The residues on $T$ are summable and cancel this integral after multiplication by $2\pi i$. This gives the gap. The computation of \eqref{II:tailD} for $S_T$ shows that the index $\ell$ is unchanged.

Choose $h+1$ ordered points, one in each inner sign set. For $d=m+1,m+3,\ldots,h$ delete the first $h-d$ of them. The remaining points $x_0,\ldots,x_d$ alternate and have the original end signs. Set
\begin{equation}\label{II:simple}
 C_\lambda(z)=\frac{c}{\prod_{i=0}^d(z-x_i)},\qquad
 \sgn c=R(x_d).
\end{equation}
Its residues alternate. On the right $S_T'$ is first negative and on the left first positive, where $C_\lambda$ has sign $(-1)^{d+1}\sgn c$. Thus all the exterior signs in \eqref{II:lambda} agree with $R$. Normalization gives order $d-m$, including $p=h-m$.

\emph{Extreme supports.}
An extreme measure cannot admit a nonproportional real gap measure $\nu$ with $|\nu|\le C|\mu|$. Indeed $\nu-(\int R\,d\nu)\mu$ then gives a nonzero two-sided variation preserving signs and norm. Conversely any nontrivial convex decomposition gives such a $\nu$.

Enlarge $I$ until every exterior group has positive mass in variation, using \eqref{II:mass}. Write $d=m+j$. Suppose $K$ contains $d+2$ support points. Take disjoint compact, strictly ordered sets $E_0,\ldots,E_{d+1}$ in $K$ around them of positive variation. Choose $s_k$ independently with law $|\mu||_{C_k}/|\mu|(C_k)$. For each resulting $T$ form
\[
 L_{qi}(T)=\int_{E_i} x^q S_T(x)\,d|\mu|(x)
       \quad (0\le q<d,\ 0\le i\le d+1).
\]
The first $d$ columns have determinant
\[
 \int_{E_0\times\cdots\times E_{d-1}}
      \prod_{a<b}(x_b-x_a)\prod_{a=0}^{d-1} S_T(x_a)\,d|\mu|(x_a)
       \ \ge c_0>0
\]
uniformly in $T$. The two null vectors obtained by prescribing the last two coordinates as $(1,0)$ and $(0,1)$ are therefore continuous and uniformly bounded. For either vector $v(T)$ extend
\[
 \nu_T|_K=\sum_i v_i(T)|\mu||_{E_i}
\]
by \eqref{II:lambda}. The $d$ vanishing moments and the derivative estimate give, uniformly,
\[
 |\nu_T\{s_k\}|\le C |k|^{m-d-1}\le C'|\mu|(C_k).
\]
Averaging gives a gap measure $\nu$ with $|\nu|\le C''|\mu|$, since for $E\subset C_k$ the probability of $s_k\in E$ is $|\mu|(E)/|\mu|(C_k)$. The two averages are independent by their restrictions to $E_d,E_{d+1}$. One is nonproportional to $\mu$.

Thus for an extreme measure $\#(\supp\mu\cap K)\le m+j+1$ at every sufficiently large cut. Moving a cut past one group increases $m$ by one and adds at least one support point. Infinitely many groups with two or more support points would violate this bound. Beyond a larger cut each exterior group therefore contributes exactly one point.

For support in $K\cup T$ let $P_b$ be the product of the $b$ omitted linear factors. By partial fractions $C_{\lambda/P_b}=C_\lambda/P_b$, since $C_\lambda$ vanishes at their roots. Hence $\lambda/P_b$ has first nonzero moment at $\ell+b$. Its sign changes are unchanged, giving $\ell+b\le h$. It needs at least $\ell+b+1$ support points. Equality is necessary for extremality by moving the cuts beyond the omissions. It is sufficient since any dominated gap variation must vanish at the omissions and have first moment index at least $\ell$ before division, by the tail bound in \eqref{II:lambda}. The resulting Vandermonde system has nullity one. At equality, with the cuts beyond the omissions, \eqref{II:simple} follows, giving alternation also at the two ends.

The norming measures form a weak star compact set in $C_0(\RR)^*$, since $\int u\,d\mu=1$ forces full norm in every limit. On contacts $x^lS(x)$ tends to zero for every $l$, so the moments of $S\mu$ are continuous there. Formula \eqref{II:tailD} gives continuity and affinity of $M_1$ with the zero convention and of $M_p$ on the compact face of order $p$. Positivity of the leading masses prevents cancellation in a convex combination. Both extrema are attained at extreme points. At order $p$, \eqref{II:simple} requires all $h+1$ inner sign sets at every sufficiently large cut, hence one point in each original sign set and each exterior group.
\end{proof}

\begin{corollary}\label{II:dim}
For the maximal sign sets $C$ of $\Lambda$ put $e=\sum_C(\#C-1)$, allowing $+\infty$. For odd $1\le j\le p$ the norming measures of order at least $j$ form a compact face $\mathcal N_j$ with
\[
                   \dim_{\mathrm{aff}}\mathcal N_j=p-j+e .
\]
In particular the norming measure is unique precisely when $p=1$ and every sign set is a singleton. In finite dimension each successive inclusion $\mathcal N_{j+2}\subset\mathcal N_j$ has codimension two.
\end{corollary}
\begin{proof}
The moment conditions and \eqref{II:mass} give closedness and the face property. First suppose $e<\infty$. Cut beyond the last nonsingleton on each side. The $N=h+1+e$ inner masses satisfy $m+j$ independent moment equations by \eqref{II:lambda}, and normalization removes one more dimension.

To attain the bound, average finitely many measures of order $p$ whose supports cover $K$, and mix the result with one measure of order $j$ from \eqref{II:simple}. All inner masses are nonzero and every outer mass has modulus at least $c(1+|k|)^{-j-1}$. A variation of the inner masses satisfying the same homogeneous moment equations has outer masses $O((1+|k|)^{-j-1})$ by \eqref{II:lambda}. Small variations preserving normalization are therefore admissible, giving dimension $N-m-j-1$.

If $e=\infty$, retain one point per sign set and any finite number of additional distinct points. For a cut containing the additions the same construction gives that many extra dimensions in $\mathcal N_j$.
\end{proof}

In Figure~\ref{II:models}, $S=\sin x/x$, $h=p+1$ and $m=1$. The residue construction with $C_\lambda=c/B$ certifies optimality directly. For $p+2$ alternating vertices, the successive dimensions are $p-1,p-3,\ldots,0$.

\section{The limiting oscillation and a sharp bound}
Put $p=2n+1$, and write $A^\#(z)=\overline{A(\bar z)}$. Define
\[
 N_n(x)=\sum_{k=0}^n\frac{(2n-k)!\,n!}{(2n)!\,k!\,(n-k)!}x^k,\quad
 B(z)=N_n(iz),\qquad W=B B^\#,\qquad v_0(z)=e^{iz}\frac{B^\#(z)}{B(z)}.
\]
The rational factor is the diagonal Pad\'e approximant to $e^{-iz}$. For the new best approximant $P_t$ at type $1+t$ put $G_t=Q-P_t$. Thus $u+G_t$ is its residual.

\begin{maintheorem}\label{II:limit}
With $\phi$ from Lemma~\ref{II:phase}, locally uniformly for $\Ima z<0$,
\[
       2e^{-i(z/t+\phi)}G_t(z/t)\ \longrightarrow\ v_0(z).
\]
On the real line the convergence holds weak star in $L^\infty$. In $L^2$ on every bounded real interval in $x$,
\[
 G_t(x/t)-\Rea\big(e^{i(x/t+\phi)}v_0(x)\big)\longrightarrow0 .
\]
Both conclusions hold for real approximants within $o(t^p)$ of the optimum. For type $1-t$ they hold with $G_{-t}$ in place of $G_t$, accuracy $o(t)$ and limiting factor $e^{-iz}$ in place of $v_0(z)$.
\end{maintheorem}

Two elementary properties of $B$ will be used. All its roots lie in the upper half-plane. In fact $N_1=1+x/2$, and for $n\ge2$ the coefficients give
\[
   N_n=N_{n-1}+\frac{x^2 N_{n-2}}{4(2n-1)(2n-3)}.
\]
Thus $N_n/(xN_{n-1})$ has positive real part for $\Rea x\ge0$, $x\ne0$, by induction. Moreover
\begin{equation}\label{II:pade}
              v_0(z)=1+i c_p z^p+O(z^{p+1}).
\end{equation}
Indeed integration by parts gives
$e^x N_n(-x)-N_n(x)=(-1)^n x^{2n+1}\int_0^1 e^{xu}u^n(1-u)^n\,du/(2n)!$.
Use $x=iz$.

\subsection*{Sampling on the two tails}
Consider both type changes $1+\epsilon t$, $\epsilon=\pm1$, using $G_{\epsilon t}$. The errors tend to one by dilation of $u$, or by normal families from above. Write $a_t=1-E_{1+\epsilon t}$. Along any sequence extract a weak star limit
\[
 v_t(x)=2e^{-i(x/t+\phi)}G_{\epsilon t}(x/t)\ \rightharpoonup^*\ v(x).
\]
The type bound makes $e^{-i\epsilon z}v_t$ uniformly bounded below the line, so Poisson extension gives locally uniform convergence there. In fact
\begin{equation}\label{II:schur}
        v(z)=e^{i\epsilon z}w(z),\qquad |w|\le1\quad(\Ima z<0).
\end{equation}
For a smooth compactly supported $f$ and any $b\in\RR$,
\begin{equation}\label{II:comb}
 \pi t\sum_{k\in\mathbb Z}(-1)^k G_{\epsilon t}(k\pi+b) f(t(k\pi+b))
 \ \longrightarrow\ \int f(x)\Rea(e^{i(b+\phi)}v(x))\,dx.
\end{equation}
Indeed smooth the signed comb at fixed width $\delta$ in the original variable, at cost $O_f(\delta)$ by the Bernstein derivative bound. Its Fourier series is absolutely convergent with only odd frequencies. Terms of modulus at least three tend to zero since the spectrum of $G_{\epsilon t}$ lies in $[-1-t,1+t]$. Equivalently insert a smooth Fourier cutoff equal to one there and supported in $[-2,2]$ on the test function side. The terms at $\pm1$ give \eqref{II:comb} on letting $\delta\downarrow0$. Since $u$ tends to zero, the left side for $f\ge0$ has limiting modulus at most $\int f$. Vary $b$ to get \eqref{II:schur}.

Let $\mu$ have order $p$ in \eqref{II:mass}, and set $M=M_p(\mu)$. On its support the deficit $1-a_t-R(s)(u+G_{\epsilon t})(s)$ is nonnegative. After multiplication by $W(ts)$ and integration against $|\mu|$ it gives
\begin{align}
 L_t&=-a_t\int W(ts)\,d|\mu|(s)-\int G_{\epsilon t}(s)W(ts)\,d\mu(s),\label{II:deficit}\\
 \liminf_{t\downarrow0}\frac{L_t}{M t^p}
 &\ \ge\ \frac1\pi\int_\RR (1-\Rea v(x))\frac{W(x)}{x^{p+1}}\,dx.\label{II:loss}
\end{align}
Indeed $W(t\,\cdot)\mu$ still has a gap by differentiation, since $\deg W=p-1$, and its variation tends to one. For \eqref{II:loss} restrict to smooth cutoffs away from zero on the scale $ts$. Lemma~\ref{II:phase} places the contacts at $k\pi-\phi+O(1/|k|)$ with signs $(-1)^k$. The displacement costs $o(1)$ after scaling by the derivative bound. Use \eqref{II:mass} and \eqref{II:comb} with $b=-\phi$ and exhaust $\RR\setminus\{0\}$.

For $\epsilon=-1$ apply this calculation with exponent one, $W=1$, to a measure of coefficient $M^*$. The last integral in \eqref{II:deficit} vanishes. The right side of \eqref{II:loss} is at least one, since the Poisson integral of $1-\Rea v$ at $-iy$ is at least $1-e^{-y}$ by \eqref{II:schur}. Divide by $y$ and let $y\downarrow0$. This proves the lower bound in \eqref{II:cost}.

\subsection*{The gain from the extra frequencies}
For $\epsilon=1$ the integral in \eqref{II:deficit} need no longer vanish. By \eqref{II:tailD},
\[
 D_\mu(\zeta)=\frac{M(1+o(1))}{\zeta^{p+1}\sin(\zeta+\phi)}
\]
away from the grid at infinity. The Cauchy transform of the weighted measure is $W(t\zeta)D_\mu(\zeta)$ since the lower moments vanish. Integrate this function times $G_t$ on the lines $\Ima\zeta=\pm1/t$, closing first on verticals in the contact gaps. The vertical integrals vanish at infinity by the two powers of decay. On the lower line $\zeta=z/t$ use $1/\sin(\zeta+\phi)\sim 2i e^{-i(\zeta+\phi)}$ and on the upper use reflection. Consequently
\begin{equation}\label{II:contour}
 \lim_{t\downarrow0}\frac{1}{Mt^p}\int G_t(s)W(ts)\,d\mu(s)
   =\frac1\pi\Rea\int_{\RR-i}\frac{v(z) W(z)}{z^{p+1}}\,dz .
\end{equation}
The integrand before passage to the limit is dominated by $C/(1+|z|^2)$. As $a_t\ge0$, \eqref{II:deficit} also gives finiteness in \eqref{II:loss}.

\begin{lemma}\label{II:optimal}
For $v$ as in \eqref{II:schur} with $\epsilon=1$ and finite integral in \eqref{II:loss},
\[
 \begin{aligned}\mathcal J(v)&=-\frac1\pi\Rea\int_{\RR-i}v(z)\frac{W(z)}{z^{p+1}}\,dz
   -\frac1\pi\int_\RR (1-\Rea v(x))\frac{W(x)}{x^{p+1}}\,dx
 \\&=c_p-\frac1\pi\int_\RR\left(1-\Rea\frac{v(x)}{v_0(x)}\right)
                  \frac{W(x)}{x^{p+1}}\,dx .\end{aligned}
\]
\end{lemma}
\begin{proof}
For $v_0$ subtract one on the horizontal line, which costs zero. Move up to the real line, passing below zero. By \eqref{II:pade} the small semicircle contributes $i\pi(i c_p)$, and the real integrals cancel. This gives $\mathcal J(v_0)=c_p$.

Put $d=v-v_0$. In the difference of horizontal integrals we may replace $dW$ by $dW(1-1/v_0)$, because $dW/v_0=(w-B^\#/B)B^2$ is analytic below and its integral after division by $z^{p+1}$ vanishes on closing downwards. The new factor cancels $p$ of the $p+1$ powers at zero. In fact $d(x)/x$ is locally integrable there by Cauchy--Schwarz and $|1-v|^2\le2(1-\Rea v)$ on the boundary. Also $d(z)\to0$ nontangentially at zero by Poisson extension of $w$, since its boundary values have mean square limit one there in the sense that the mean of $|w-1|^2$ tends to zero. Thus the semicircle contributes zero by dominated convergence. Moving to the boundary (first to height $-\delta$ off the semicircle) now gives the identity by subtraction.
\end{proof}

With a minimizing measure, \eqref{II:deficit}--\eqref{II:contour} give
$\limsup a_t/t^p\le M_*\mathcal J(v)\le c_p M_*$
along every convergent subsequence. Equality forces $v=v_0$ since $|v_0|=1$ on the line.

\section{Attaining the coefficient}
A quotient $B^\#/B$ with $B(0)=1$ and $\deg B=n$ has $2n$ real parameters. A constant phase supplies one more. The resulting $p$ variations correspond to the moments of degrees $0,\ldots,p-1$ in \eqref{II:mom}.

\subsection*{Separating the two frequencies}
Take a real smooth Fourier multiplier supported in $(1/2,3/2)$ equal to two near one and apply it to $G$ to obtain $Z$. Write $U=\Ima Z$ on the line and $G_0=G-\Rea Z$, taking entire extensions by reflection. Then $Z$ has frequencies in $[1/2,1]$, $G_0$ has type strictly below one and
\begin{equation}\label{II:splitwave}
             Z(x)=Z_*(x)+O_N(|x|^{-N}),\qquad
             G_0(x)=O_N(|x|^{-N})
\end{equation}
on the tails. Indeed $G=R-u$. In convolution with the Schwartz kernel use \eqref{II:phaseexp} to arbitrarily high order and expand each inverse power at $x$ over displacements up to $|x|/2$. Every positive moment of the kernel modulated at either frequency vanishes.

For a measure of order $j$ we have
\begin{equation}\label{II:mom}
 \int x^l U(x)\,d\mu(x)=0\quad(0\le l<j),\qquad
 \int x^j U(x)\,d\mu(x)=M_j(\mu).
\end{equation}
The integrals exist since $U$ decreases rapidly on the contacts. For $0<a<1/2$ the gap gives $\int e^{-iax}Z(x)\,d\mu(x)=0$. Differentiate up to $j-1$ times and pass to zero. For the last identity subtract the value at $a=0$ in the equation weighted by $x^{j-1}$ and take real parts. This gives
\[
 \int x^{j-1}\sin(ax)U(x)\,d\mu(x)
     =\int x^{j-1}(1-\cos(ax))\Rea Z(x)\,d\mu(x).
\]
Divide by $a$ and use \eqref{II:mass}, \eqref{II:splitwave} and Riemann sums with spacing asymptotic to $\pi a$. The right side tends to
$M_j\int_\RR \frac{1-\cos x}{\pi x^2}\,dx=M_j$.

\subsection*{The finite adjustment}
Put $D=c_pM_*$. For every $\delta>0$ there are a real polynomial $q$ of degree below $p$ and a real Schwartz function $H$ of Fourier support compactly contained in $(-1,1)$ such that on $\Lambda$, with $A(x)=c_p x^p+q(x)$,
\begin{equation}\label{II:ineq}
  R(x)(A(x)U(x)+H(x))+D(R(x)\Rea Z(x)-1)>-\delta .
\end{equation}
To see this, all the terms on the left belong to $C_0(\Lambda)$ by \eqref{II:splitwave}. Separate their affine space from the open set of functions with infimum greater than $-\delta$ if they are disjoint. The separating functional must be positive. Normalize it to a probability $\rho$ and put $\mu=R\rho$. Varying $H$ gives the gap, and varying $q$ forces order $p$ by \eqref{II:mom}. The integral of the left side is then $c_p M_p(\mu)-D\ge0$, contradicting separation. For the decrease of type, the same argument with $A=-x$, no polynomial variation and $D=-M^*$ works, since $M^*-M_1(\mu)\ge0$.

To prescribe the coefficients of $q$, vary a complex polynomial $B_t$ of degree $n$ near $B$ with $B_t(0)=1$ and a real constant $\beta_t$ near zero. For
\[
 V_t(z)=e^{i(z+\beta_t)}B_t^\#(z)/B_t(z)
\]
the first $p$ Taylor coefficients of the phase at zero, starting with the constant, are local coordinates. In fact the infinitesimal phase is
$\dot\beta-2\Ima(\dot B/B)$ on the line. After multiplication by $W$ it is a real polynomial of degree at most $2n$. Vanishing to order $p$ forces it to be zero. Evaluation at zero gives $\dot\beta=0$ and coprimality of $B,B^\#$ gives $\dot B=0$. Apply the inverse function theorem, prescribing coefficient $t^{p-l}[x^l]q$ for $0\le l<p$. By \eqref{II:pade},
\begin{equation}\label{II:local}
 V_t(tx)=1+i t^p A(x)+o(t^p)
\end{equation}
locally uniformly. On $\RR$ we have $|V_t|=1$ and
$|V_t(tx)-1|\le C t^p(1+|x|)^p$ by Taylor's theorem for small $|tx|$ and boundedness elsewhere. For a decrease simply take $V_t(z)=e^{-iz}$ and use \eqref{II:local} with exponent one and $A=-x$.

\begin{proof}[Proof of Theorems~\ref{II:law} and \ref{II:limit}]\markpf{law}
Write $k=p$ for an increase and $k=1$ for a decrease. Use the trial residual
\begin{equation}\label{II:trial}
       u+G_0+(1-D t^k)\Rea\big(Z(x)V_t(tx)\big)-t^k H(x).
\end{equation}
For an increase subtract the principal parts of $Z(z)V_t(tz)$ before taking the real part. This changes \eqref{II:trial} uniformly by $O(e^{-c/t})$. Indeed in the $tz$ coordinate take fixed small circles about the roots of $B$, contained strictly above the line. On them $Z(z)=O(e^{-\Ima z/2})$ by its positive spectrum and $V_t(tz)$ is uniformly bounded. Integrate the Cauchy kernel around the circles. The corrected product is entire of type at most $1+t$. For a decrease the frequency shift takes $[1/2,1]$ into $[1/2-t,1-t]$. Thus both trials are admissible for small $t$.

On compact sets \eqref{II:local} gives the change from $R$ as
$-t^k(AU+H+D\Rea Z)+o(t^k)$. At each contact \eqref{II:ineq} bounds the resulting absolute value to first order by $1-(D-\delta)t^k$. For a sequence tending to infinity, replace $Z$ by $Z_*(x)$ in the change from $R$. This costs $o(t^k)$ by \eqref{II:splitwave} and the polynomial bound after \eqref{II:local}. The result is
$(1-Dt^k)\Rea(Z_*(x)V_t(tx))+o(t^k)$.
Any bounded sequence approaching the supremum has a subsequential limit in $\Lambda$. Letting $\delta\downarrow0$ proves \eqref{II:gain} and \eqref{II:cost} by the opposing bounds in Section~II.4.

Strict decrease follows from monotonicity and the positive gain. At a type with $p>1$ the left slope is strictly smaller than the right slope. Subtract a rational slope strictly between them to obtain a strict local minimum. For each rational slope such minima are countable, by isolating them on intervals with rational endpoints.

\markpf{limit}The sharp gain forces equality in Lemma~\ref{II:optimal} along every convergent subsequence. An $o(t^p)$ excess does not change the argument, using the achieved norm in the deficit. For a decrease even with $o(t)$ excess we have equality in the bound following \eqref{II:loss}. Hence $(1-\Rea v(-iy))/y\to1$ by monotone convergence of the Poisson integrals divided by $y$. Thus $1-\Rea w(-iy)=o(y)$ in \eqref{II:schur}. The same Poisson argument forces $w=1$. This proves the asserted weak star and analytic limits. For the mean square assertion take a bounded interval $J$ away from zero. The model wave in Theorem~\ref{II:limit} has squared integral tending to $|J|/2$ and the same limiting inner product with $G_t(x/t)$ by weak star convergence. The derivative $G_t'(x/t)$ has the analogous property with the wave shifted in phase by $\pi/2$, by integration by parts first with smooth cutoffs. Each squared integral thus has lower limit at least $|J|/2$.

Their sum is at most $|J|+o(1)$. Indeed every limit of translates at these points is real of type at most one and bounded by one on the line, hence satisfies $g^2+(g')^2\le1$. For this last inequality truncate on $[-A,A]$ at degree $\lceil(1+\eta)A\rceil$ by Chebyshev expansion. On the ellipse of parameter $e^v$ the bound is $e^{A\sinh v}$, so errors in value and derivative vanish for small fixed $v$. Apply the trigonometric Bernstein inequality after substituting $A\cos u$, then send $A\to\infty$ and $\eta\downarrow0$. Normal families give the claimed upper bound uniformly on $J$. This proves the squared norm convergence, and uniform boundedness handles a neighbourhood of zero.
\end{proof}

\section{Spline smoothness, contact signs and the sharp linear case}
\begin{maintheorem}\label{II:knots}
For a continuous nonpolynomial spline of degree at most $d$ with $k$ genuine knots, let $p$ be the order in \eqref{II:gain} and $e$ the excess in Corollary~\ref{II:dim}. At a knot $x_i$ let $s_i$ be the largest order through which the two adjacent polynomials have matching derivatives, including order zero. Put $a_0=\#\{i:s_i=0,\ x_i\in\Lambda\}$ and let $e_0$ count gaps between consecutive contacts of equal sign whose interiors contain no knot with $s_i=0$. Then
\begin{equation}\label{II:budget}
\begin{aligned}
 p+1+e+e_0&\le a_0+\sum_{i=1}^k\big(d+1-\max(1,s_i)\big),\\
 p+2e&\le\sum_{i=1}^k(d+1-s_i)-1.
\end{aligned}
\end{equation}
In particular $p\le dk+a-1$ if $a$ knots are contacts. For $C^{d-1}$ splines,
\[
       p+2e\le2k-1,\qquad \dim_{\rm aff}\mathcal N_1\le2k-2.
\]
Equality in the dimension bound holds precisely when $p=2k-1$. Then every contact sign alternates and $\mathcal N_p$ is a singleton. In degree one all knots must then be contacts, and positive sums of $k$ translates of $|x|$ attain equality for every $k$.
\end{maintheorem}
\begin{proof}\markpf{knots}
Take $Q=F*\psi$ as in Section~II.2. The contacts are locally finite since $P$ cannot be polynomial by the gap and the contact signs on the rays. The exterior groups are singletons by Lemma~\ref{II:phase}. Thus $\#K=h+1+e$ and $D_0=\#K-m=p+1+e$ by Theorem~\ref{II:duality}. Multiply $S$ by the linear factors of $K$. Jensen's formula and \eqref{II:prodS} give, with $x$ measured from any fixed real centre avoiding contacts and zeros of $P^{(d+1)}$, and $w(x)=\log^+(A/|x|)$,
\[
 \sum_{\text{contacts}} w(x)=2A/\pi+D_0\log A+O(1),\qquad
 \sum_{\text{real zeros of } P^{(d+1)}} w(x)\le 2A/\pi+O(1).
\]
Take arbitrarily large radii $A$ with both intercepts bounded away from contacts. For the second estimate $P^{(d+1)}$ is bounded on the line by \eqref{II:rapid}.

Start a list with the contacts except for the $a_0$ corners where differentiability can fail. Each listed point is a zero of $R'$. In each of the $e_0$ gaps insert one further zero by Rolle's theorem. This changes the first sum by $(e_0-a_0)\log A+O(1)$, since the tails alternate. Choose the centre off the finitely many inserted points as well.

At step $j=1,\ldots,d$ pass from zeros of $R^{(j)}$ to zeros of $R^{(j+1)}$. Between consecutive listed points choose one Rolle point unless the open interval contains a knot with $s_i<j+1$. The endpoints cause no further loss. Each is a point where the preceding derivative is continuous, by construction. A knot therefore costs at most one interval at each of $d+1-\max(1,s_i)$ steps. The last list consists of distinct zeros of $P^{(d+1)}$.

For the weighted count assign each interval the mean of its endpoint weights. Their sum is the old sum, and each omitted interval costs $\log A+O(1)$. On either tail the new zero differs from the midpoint by $O(1/|x|)$, since the residual and its fixed derivatives differ from those of $\cos(x+\phi)$ by $O(1/|x|)$ by Lemma~\ref{II:phase} and \eqref{II:rapid}. The limiting zeros are simple. Replacing the mean weight by the weight at that zero costs $O(|x|^{-2})$ by Taylor's formula, except within bounded distance of the cutoffs. These neighbourhoods and the fixed central interval cost $O(1)$ altogether. Comparing logarithmic coefficients gives the first inequality.

Every equal-sign gap not counted by $e_0$ uses a different nondifferentiable knot outside $\Lambda$. Hence $e-e_0\le\#\{i:s_i=0\}-a_0$, giving the second inequality. Now $\dim_{\rm aff}\mathcal N_1=p-1+e$ by Corollary~\ref{II:dim}. For $C^{d-1}$ splines the second inequality gives $\dim_{\rm aff}\mathcal N_1\le2k-2-e$, and both equality assertions follow. In degree one the first inequality requires $a_0=k$ at maximal order.

For sharpness $k=1$ is immediate. Let $k\ge2$. Denote by $P_a$ the even best type one approximant to $|x|$ on $|x|\ge a>0$, of error $B_a$. The substitution $x^2=y^2+a^2$ identifies even entire functions of type at most one in the two variables, since the radii differ by $o(1)$ at infinity. The transformed target $\sqrt{y^2+a^2}$ differs from $|y|$ by a $C_0$ function. Thus the existence, norming measure and uniqueness argument of Section~II.2 applies, and $B_a$ is positive by the branch points. It is continuous by uniform comparison and nonincreasing by restriction. Normal families and uniqueness give local uniform continuity of $P_a$ in $a$, including at zero.

\emph{Convexity on the omitted interval.} Approximate $\sqrt{\tau+a^2}$ in $\tau=y^2\in[0,l^2]$, $l=2N$, by a polynomial $H_N$ of degree below $N$. The errors tend to $B_a$ and $H_N(x^2-a^2)\to P_a(x)$ locally uniformly. Indeed subtract the convolution of the transformed target with $\psi$, dilate the bounded entire part by $b'<1$ close to one and truncate in $y$ at degree $2N-2$. Dilation costs $o(1)$ as $b'\uparrow1$ since the remainder is in $C_0$. For $b'>b$ the ellipse estimate costs $O_v(N^C e^{b'l\sinh v-(2N-2)v})$ for small fixed $v>0$. Conversely subtract the convolution truncations from the minimizing polynomials. The bounded differences have Bernstein--Walsh factor $\exp((2N-2)|\Ima\arccos(y/l)|)\to e^{|\Ima y|}$. Compactness and uniqueness give the assertion.

The alternating contacts in $\tau$ include both endpoints by Rolle's theorem and start with negative error by divided differences. For the internal ones $\tau_j$ in increasing order,
\[
 l\sin\frac{(j-1)\pi}{2N-2}\le\sqrt{\tau_j}\le l\sin\frac{j\pi}{2N}.
\]
Indeed in $q=1-2\tau/l^2$ the normalized negative error $g$ has positive derivatives of orders $N,N+1$. For contacts $q_i$ in increasing order and $b_{hi}=-\cos(i\pi/h)$, failure of $b_{Ni}\le q_i$ makes the divided difference of $g-T_N$ on $q_0,\ldots,q_i,b_{Ni},\ldots,b_{NN}$ nonpositive. Failure of $q_i\le b_{N-1,i}$ for $i<N$ does the same for $g+T_{N-1}$ on $b_{N-1,0},\ldots,b_{N-1,i},q_i,\ldots,q_{N-1}$, where $T_j$ denotes the Chebyshev polynomial.

Pass to simultaneous limits, denoted by the same $\tau_j$, so $(j-1)\pi\le\sqrt{\tau_j}\le j\pi$. The alternating signs keep the contacts distinct. The derivative $H_N'$ interpolates $(2\sqrt{\tau+a^2})^{-1}$ at the interior nodes. Interpolate its integral $\pi^{-1}\int_0^\infty(\tau+a^2+v^2)^{-1}\,dv$ and set $v=xu$. The kernel remainder is the kernel times the product below, giving in the limit
\[
  1-P_a'(x)=\frac2\pi\int_0^\infty
     \prod_{j\ge1}\frac{a^2+\tau_j-x^2}{a^2+\tau_j+x^2 u^2}
                                  \frac{du}{1+u^2}\qquad(x>0).
\]
The lower bounds on the nodes justify convergence and domination for fixed $x$. Thus there are no other stationary points outside, and $P_a$ is strictly convex inside, with $P_a(a)=a+B_a$, $0<P_a'(a)<1$.

Partition $[-a,a]$ into $k-1$ intervals with equal maximum vertical errors of the chords of $P_a$. The error on one interval increases strictly under enlargement. Splitting off the first interval and matching its increasing error to the decreasing common error on the rest proves existence, uniqueness and continuity by induction. The common error tends to zero with $a$. For large $a$ it tends to infinity. Indeed $P_a(\sqrt a\,v)/\sqrt a$ after subtraction of its value at zero converges uniformly on $[1,2]$ to a strictly convex function. In the derivative formula the product tends to $\exp(-v^2(1+u^2)/2)$ by
$\sum_j(a^2+\tau_j)^{-1}=1/(2a)+O(a^{-2})$ and $\sum_j(a^2+\tau_j)^{-2}=O(a^{-3})$. Integrate the bounded derivatives from zero. One interval covers length at least $1/(k-1)$ in this scale, proving divergence.

Choose $a$ with common error $2B_a$. Inside use the chord polygon lowered by $B_a$, outside use $|x|$. The slopes and symmetry give a positive sum of $k$ translates of $|x|$, with coefficients half the slope jumps. The exterior lower bound certifies optimality. All contacts alternate. An even norming measure for the transformed problem lifts by splitting each mass equally between $\pm\sqrt{y^2+a^2}$, since every even test transforms back. It omits all $2k-3$ contacts strictly inside. Hence \eqref{II:lambda} requires at least $m+2$ other points in $K$. Thus $p=\#K-1-m\ge2k-2$. Oddness and the upper bound prove equality.
\end{proof}

\begin{corollary}\label{II:pair}
For $U_b(x)=\max(|x|,b)$ write $B(b)=E_1(U_b)$. At some $a>0$ and for a constant $C>0$,
\[
 B(a+h)= B(a)(1+h/a)- C h^3+o(h^3)\qquad(h\downarrow0).
\]
The left derivative is strictly less than $B(a)/a$.
\end{corollary}
\begin{proof}
Take the single chord in the proof of Theorem~\ref{II:knots}. By evenness the lowered chord is the constant $a$. Thus $p=3$. Since $E_{1+t}(U_a)=B(a(1+t))/(1+t)$, Theorem~\ref{II:law} gives $C=B(a)M_*/(12a^3)$ with the measures normalized there. The left derivative equals $B(a)(1-M^*)/a$.
\end{proof}

\section{Simultaneous changes of type and target}
The measures in Theorem~\ref{II:duality} describe the response to a change of target at \emph{every} scale up to $t^p$. Continue with the normalization $\sigma=E_1=1$. Let $\mathcal N_r$ consist of the norming measures of order $j\ge r$ in \eqref{II:mass}, and put $C_r(\mu)=c_jM_j(\mu)$ if $j=r$ and zero if $j>r$. By the moments in Theorem~\ref{II:duality}, $\mathcal N_r$ is a compact face and $C_r$ is continuous and affine on it.

\begin{maintheorem}\label{II:selection}
For $0<r\le p$ and real $V\in C_0(\RR)$,
\begin{equation}\label{II:var}
 \lim_{t\downarrow0}\frac{E_{1+t}(F+t^r V)-1}{t^r}
     =\max_{\mu\in\mathcal N_r}\left(\int V\,d\mu-C_r(\mu)\right).
\end{equation}
The maximizing measures are precisely the weak star limits of norming measures at type $1+t$ for targets $F+t^r(V+o(1))$, allowing the remainder to vary in $C_0$ with norm tending to zero.
\end{maintheorem}

\begin{proof}\markpf{selection}
Take a measure of order $j\ge r$. In Section~II.4 use the Pad\'e polynomial for order $j$ and the best approximant to the perturbed target. The deficit \eqref{II:deficit} acquires the extra term $-t^r\int V(s)W(ts)\,d\mu(s)$. The contour contribution is $O(t^j)$ by \eqref{II:contour}, so for $j>r$ discarding the nonnegative deficit suffices. For $j=r$ the same limiting inequality \eqref{II:loss} holds since the perturbation is uniformly small. Its integral is finite because $a_t\ge-t^r\|V\|_\infty$. Lemma~\ref{II:optimal} gives the lower bound on the error in \eqref{II:var}.

For the reverse bound let $D$ be the negative of the displayed maximum. Take the smallest odd integer $k\ge r$, and use $A=q+\mathbf1_{\{k=r\}}c_k x^k$ with $\deg q<r$. In \eqref{II:ineq} replace $H$ by $H-V$. The same separation works since the vanishing constraints with integral indices $l<r$ select precisely $\mathcal N_r$ by \eqref{II:mom}. Use the phase of order $k$ in Section~II.5, prescribing the lower coefficients as $t^{r-l}[x^l]q$ for $l<r$, zero for $r\le l<k$. Then $V_t(tx)=1+i t^r A(x)+o(t^r)$ locally, and the global bound is $C t^r(1+|x|)^k$ for the difference from one. Apply \eqref{II:trial} with scale $t^r$ and add $t^r V$. This proves \eqref{II:var}.

Write $f_t(V)$ for the quotient in \eqref{II:var}, $f$ for the limit. All are convex and $1$-Lipschitz. The subgradients of $f_t$ are the norming measures at the perturbed target, by duality on $C_0$ after subtraction of $Q$. Indeed the distance is the support function of the weak star compact unit ball of measures with the prescribed gap. Likewise the subgradients of $f$ are precisely the maximizers, since the displayed maximum is over a compact convex set with affine penalty. Both statements follow also by taking directional derivatives and separating. The subgradient inequality gives the asserted inclusion for limits.

Conversely let $\mu$ maximize and fix real test functions $v_1,\ldots,v_b\in C_0$. Put $Lx=\sum x_i v_i$ and minimize on $\RR^b$
\[
              f_t(V+Lx)-\int Lx\,d\mu+\tfrac12 |x|^2 .
\]
The minimizers $x_t$ are bounded and tend to zero, since convergence is uniform on compact sets and the limiting minimizer is uniquely zero. By the subgradient condition some norming measure $\nu_t$ at $V+Lx_t$ satisfies $\int v_i\,d(\nu_t-\mu)=-(x_t)_i$. Indeed the projected maximizing set is compact convex and gives the full subdifferential of the first term. Exhaust a countable dense set of tests by a diagonal choice, requiring also $\|Lx_t\|_\infty\to0$. This realizes $\mu$.
\end{proof}

In the last two panels of Figure~\ref{II:models} a perturbation of order strictly between one and three already excludes the measures with an inverse-square tail. At order three the inverse-fourth tail contributes its coefficient divided by twelve.

\begin{research}\label{question-3}
For a continuous spline $F$ with finitely many knots, is the set of $\sigma>0$ where $E_\sigma(F)$ fails to be differentiable locally finite?
\end{research}
\begin{research}\label{question-4}
For which $a>0$ does every continuous real $F$ with $F(x)=O((1+|x|)^{-a})$ have an odd leading order of improvement at every positive type with positive error?
\end{research}
\par\endgroup

\par\Needspace{7\baselineskip}


\begin{thebibliography}{99}\raggedright
\bibitem{lub} D. S. Lubinsky, \href{https://lubinsky.math.gatech.edu/Research\%20papers/BrnstnDec05CA.pdf}{On the Bernstein constants of polynomial approximation}, \emph{Constr. Approx.} \textbf{25} (2007), 303--366.
\bibitem{ey} A. Eremenko and P. Yuditskii, \href{https://arxiv.org/abs/math/0604324}{Uniform approximation of $\operatorname{sgn}(x)$ by polynomials and entire functions}, arXiv:math/0604324.
\end{thebibliography}
\end{document}